\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Power of Random Variable Order in Probabilistic OBDDs},pdfauthor={Junho Yeo},pdfsubject={Ordered binary decision diagrams, residue promises, and randomised computation}}

\newtheorem{theorem}{Theorem}
\newtheorem{principal}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\priv}{\mathrm{priv}}
\newcommand{\perm}{\mathrm{perm}}
\newcommand{\one}{\mathrm{one}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\F}{\mathbb F}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\com}{\mathrm{com}}
\newcommand{\PM}{\mathrm{PartialMOD}}
\newcommand{\Law}{\mathcal L}
\newcommand{\clink}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\dlink}[2]{\href{https://doi.org/#1}{#2}}

\begin{document}

\title[Random variable order in probabilistic OBDDs]{The Power of Random Variable Order\\ in Probabilistic OBDDs}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{21 December 2026}
\thanks{Preprint. Copyright 2026 Junho Yeo. Article:
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code: \href{https://opensource.org/license/mit}{MIT}}

\begin{abstract}
We resolve the question posed by Ablayev, Gainutdinova, Khadiev and
Yakary{\i}lmaz (2014) for non-stable probabilistic OBDDs computing
PartialMOD under both natural conventions for success. For every fixed
$k\ge0$ and every fixed positive advantage over guessing, the exact
eventual width is $N=2^{k+1}$. If the advantage need only be positive
and may depend on the input length, the exact eventual width is three
for $k\ge1$ and two for parity. We determine the fixed-order width up
to constant factors for every prescribed advantage $0<\varepsilon\le1/6$.

Randomising the reading order can reduce the width by a polynomial
factor even for total symmetric Boolean functions. At length $n=m^3$,
testing divisibility of the Hamming weight by a prime power $m$ with
success at least $2/3$ on every input requires more than $m/33$ states
in any common order, even with a free shared seed. A single deterministic
table and readout suffice with $O(m^{2/3}\log^2 m/\log\log m)$ states
if $\lceil\log_2 n\rceil+2$ fair bits select an order with at most one
descent. For every modulus we give a total predicate with width ratio
at least $m^{1/3-o(1)}$. For PartialMOD at length $N^3$ we obtain a
width ratio $\Omega(N^{1/3})$ with one fixed table and an explicit order
selector. At width $N/2+1$ for $N\ge8$, the optimal advantage decays on
the length scale $N^3$ in a common order and $N^4$ when a shared seed
can also choose the order.

\end{abstract}
\maketitle

\section{What can a random order change?}\label{sec:intro}

Suppose a machine must decide whether the number of ones in a binary
word is divisible by $m$. An exact counter visits the same final state
in every reading order. Even a randomised machine can disregard any
\emph{fixed} permutation: on a symmetric problem it has merely renamed
the coordinates. What changes if the permutation itself is random and
the machine is never told which permutation it received?

A counter that changes its modulus once depends on two counts: the total
weight and the weight seen before the change. A random order can make
the latter count a reliable estimate of a prescribed fraction of the
former, on each fixed input. This lets two small counters, used in
succession, approximate a phase with a much larger denominator. On a
total function a single such phase has a further difficulty: a rejected
weight may lie very close to an accepted one. We use the observed bits
themselves to select among several phases. The selector outside the
machine still chooses only the order.

\subsection{Programs and randomness}\label{sec:model}
A fully layered ordered binary decision diagram (OBDD) reads each
coordinate once. The initial state is fixed. At every cut, including
the last, at most $K$ states are available. At each level a stochastic
kernel specifies the next state given the current state and input bit.
A final kernel gives the distribution on a finite output alphabet $Y$.
If $K\ge |Y|$, the readout can be folded into the last transition to
labelled states. We allow a randomised readout also at smaller widths.
The program may change with $n$, and the kernels may change with the
level. The order is always chosen before seeing any input bit.

With \emph{private coins} ($\priv$), only the state carries information
between levels. All fresh choices are independent. A free \emph{shared
seed}, independent of the input, may select the kernels. The order is
common to all seeds in model $\com$ and may also be selected by the
seed in model $\perm$. In either shared model one can presample a
deterministic table: choose the next state for every level, state and
bit, and the output for every terminal state. Each entry is consulted
at most once on a run. At fixed $n,K,Y$ this gives a distribution on
finitely many tables and orders, with arbitrary real probabilities,
preserving the output law for each word. A seed-dependent initial state
could also be absorbed into the first transition.

In the \emph{order-only} model ($\one$), the same deterministic transition
table and readout serve every seed. The transitions are indexed by level,
state and bit, not by the original coordinate name. For a problem modulo
$m$, at most $\lceil\log_2 n\rceil+\lceil\log_2 m\rceil$ independent
fair bits select an order $i_1,\ldots,i_n$ with at most one descent, that
is, at most one $j$ with $i_j>i_{j+1}$. Equivalently, read a subset in
increasing order and then its complement in increasing order. The split
may depend on the seed. The level and the circuitry supplying the order
are external to the width. No model permits replay or adaptive ordering.

Let $W_\star(f;n,m)$ denote the minimum width for success at least $2/3$
on \emph{each} word whose weight modulo $m$ belongs to the domain of $f$,
a Boolean labelling of residues. Success is over the program's coins and
choice of order. Write $\Z_m=\Z/m\Z$. We assume $m\ge2$ and $n\ge1$;
unqualified logarithms are natural. Exact counting and the model
inclusions give, with arguments suppressed,
\[
 W_{\perm}\le W_{\com}\le W_{\priv}\le m,
 \qquad W_{\perm}\le W_{\one}\le m.
\]
The two unrestricted shared models differ only in the choice of order.
In model $\perm$ one can equivalently shuffle uniformly, independently
of the selected table. Indeed, uniformly relabel the input coordinates
of any successful lottery. The guarantee survives by symmetry, and
given any original seed the new order is uniform. Conversely the seed
can supply the shuffle.
This last equivalence need not preserve the order-only restriction.
All width ratios below compare numbers of states, not bits of memory.

\subsection{Total functions}
For every subset $J$ of the distinct prime divisors of $m$, put
\[
 a_J=\sum_{p\in J}m/p\pmod m.
\]
These residues are distinct: reducing modulo the full power of $p$ in
$m$ detects membership of $p$ in $J$. Call them the \emph{corners}.
Let $f_m$ accept just the corners with $|J|$ even. For a prime power
this is ordinary divisibility. If $2\mid m$ but $4\nmid m$, define $g_m$
to agree with $f_m$ on the corners and with parity elsewhere. Exactly
half the residues are positive for $g_m$: toggling 2 changes both
parities on the corners. This is a count of residues, not of words.

\begin{principal}[A separation without a promise]\label{th:total}
At $n=m^3$, each of the total functions $f=f_m,g_m$, where defined,
satisfies
\[
 W_{\com}(f;n,m)>m/33,\qquad
 W_{\one}(f;n,m)\le m^{2/3+o(1)}.
\]
For divisibility by a prime power the latter bound is
$O(m^{2/3}\log^2m/\log\log m)$. The selector needs at most
$\lceil\log_2 n\rceil+2$ bits. On primorials $m=\prod_{p\le x}p$,
each pair of oppositely labelled residues can be distinguished exactly
in a fixed order with $O(\log m)$ states.
\end{principal}

The last assertion rules out a lower bound obtained simply by finding a
hard pair. It is the joint pattern of answers that forces large width.
A large least period alone is insufficient. For example, ordinary
divisibility by $m=pq$ for distinct primes has least period $m$ but
is different from $f_m$. Choosing uniformly among constant rejection
and the two individual divisibility tests gives success at least $2/3$
on every word at width $\max\{p,q\}$.

The exponent in Theorem~\ref{th:total} is proved below. A separate
Lean proof gives exponent $7/8$ for a dyadic family of divisibility
predicates; see Section~\ref{sec:verification}.

\subsection{PartialMOD and the non-stable OBDD question}\label{sec:agky}
Put $N=2^d$, $d=k+1\ge1$. The function $\PM_n^k$ accepts weights
congruent to $0$ and rejects weights congruent to $N/2$ modulo $N$.
No other input is promised. Write $W_\star(n,N;\varepsilon)$ for the
minimum width at worst-case success $1/2+\varepsilon$, and abbreviate
$W_\star(n,N;1/6)$ to $W_\star(n,N)$.

In 2014 Ablayev, Gainutdinova, Khadiev and Yakary{\i}lmaz (AGKY)
asked for the bounded-error probabilistic width of this problem without
the stability restriction~\cite[Sec.~3, p.~5, after Remark~1]{agky}.
A stable program uses the same pair of transition matrices at every
level. Here \emph{non-stable} means that the pair may vary with the level.
The order is fixed for each program. AGKY define the advantage for one
program $P_n$ in Section~2 and take a fixed $\varepsilon$ in Appendix~A.
We give the exact eventual width under both readings.

\begin{principal}[The non-stable PartialMOD question]\label{th:agky}
Fix $k\ge0$. In the probabilistic OBDD model of AGKY the following hold.
\begin{enumerate}
\item \emph{Fixed advantage.} For each $0<\varepsilon\le1/2$ there is
$n_0(k,\varepsilon)$ such that $W_{\priv}(n,N;\varepsilon)=N$ for every
$n\ge n_0(k,\varepsilon)$.
\item \emph{Strict advantage.} If a separate $\varepsilon_n>0$ may be
chosen for each length, then for $n\ge2N-1$ the minimum width is three
when $k\ge1$. For $k=0$ it is two at every positive length.
\end{enumerate}
\end{principal}

Our finite-length estimate uses a distribution on words that does
not depend on the reading order. At cutpoint $1/2$ it applies even
to a shared seed choosing both the table and the order. Consequently
the same argument establishes part~(1) and the prescribed
subexponential case below. It does not require a uniform choice of
transition matrices across lengths.

In both parts of Theorem~\ref{th:agky} the program may vary with $n$.
In part~(2) the minimum is over programs whose success is strictly
above $1/2$ on every promised word: finiteness gives a common positive
margin at that length. This does not require meeting a sequence of
margins specified in advance. Indeed, for fixed $k$ even a prescribed
sequence with $0<\varepsilon_n\le1/2$ and $\log(1/\varepsilon_n)=o(n)$ eventually requires $N$
states. This lower bound holds even in model $\perm$
(Section~\ref{sec:fair}). In contrast, with a free shared seed the
strict minimum is two in either order model for $n\ge2N-1$
(Section~\ref{sec:point}).

\smallskip\noindent\textit{Equivalence of models.}
AGKY use a zero--one initial probability vector, a permutation of the
coordinates, two left-stochastic matrices at each level and a final
accepting set~\cite[Sec.~2, p.~3]{agky}. These are private coins: the
column indexed by the current state gives the next-state law and the
accepting set gives a deterministic readout. Conversely, at width at
least two, compose a binary readout with the last transition, sending
its two outputs to designated rejecting and accepting states. This
preserves width and acceptance probabilities, though not necessarily
stability. At width one a positive margin requires only one answer to
occur, for which a constant accepting or rejecting readout suffices.
Neither a free seed nor a random order is needed for either upper bound
in Theorem~\ref{th:agky}.

\subsection{Width, advantage and the choice of order}
The quantitative question between these two conventions is how many
states suffice for a \emph{prescribed} advantage. The answer for a
fixed order also explains the size of the gain from changing the order.

\begin{principal}[The cost of a common order]\label{th:fixed}
For $N=2^d\ge4$ the widths at $n=N^3$ satisfy
\begin{equation}\label{eq:gap}
 W_{\com}(n,N)>N/33,\qquad W_{\one}(n,N)=O(N^{2/3}),\qquad
 W_{\com}(n,N)/W_{\one}(n,N)=\Omega(N^{1/3}).
\end{equation}
The upper bound uses $4d$ fair bits and a polynomial-time selector.
Uniformly for $n\ge1$,
\begin{equation}\label{eq:fixed}
 W_{\com}(n,N)\asymp W_{\priv}(n,N)\asymp\min\{N,1+\sqrt{n/N}\}.
\end{equation}
\end{principal}

Thus allowing shared randomness but keeping a common order saves at
most a constant factor for this problem. Allowing the seed to change
the order can save an unbounded factor even if it loses all control
over the transition table. For both the promise and the total problems,
the lower bounds use one common-order test (Section~\ref{sec:signed}).
Sections~\ref{two} and~\ref{sec:sparse} construct the two order-only
algorithms. The short list for Theorem~\ref{th:total} is nonuniform.

More generally, for $0<\varepsilon\le1/6$ put
\begin{equation}\label{eq:target-scale}
 X=\min\left\{N,1+\sqrt{\frac{n}{N\log(1/\varepsilon)}}\right\}.
\end{equation}
For $N\ge4$ and $n\ge1$, Section~\ref{sec:margin-width} proves
\[
 X/4000\le W_{\com}(n,N;\varepsilon)\le W_{\priv}(n,N;\varepsilon)\le16X.
\]
At a fixed width $K$, the optimal common-order advantage has a critical
exponential rate (Section~\ref{sec:common-rate}). At $K=N/2+1$ and
$N\ge8$, the characteristic lengths for exponential decay are cubic
for private coins and common orders, but quartic when the seed can
select the order (Section~\ref{sec:order-rate}). Here the latter seed
may also select the table. We next compare the lengths at which even a
one-state saving becomes impossible for success $2/3$.

\subsection{How long does the advantage persist?}
For PartialMOD write $T_\star(N)$ for the least $t$ such that
$W_\star(n,N)=N$ at all $n\ge t$, or infinity if there is no such $t$.
One subcritical witness at length $n$ implies $T_\star(N)>n$ without a
monotonicity assumption.

\begin{principal}[Saturation lengths]\label{main}
As $N$ tends to infinity through powers of two, the following bounds
hold.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Model & Lower bound on $T_\star(N)$ & Upper bound on $T_\star(N)$\\
\midrule
Private coins & $\Omega(N^3d^{1/3})$ & $O(N^3d^{3/2})$\\
Shared seed, common order & $\Omega(N^3d)$ & $O(N^3d^{3/2})$\\
Shared seed, unrestricted order & $\Omega(N^4)$ & $O(N^4)$\\
One descent, order only & $\Omega(N^4)$ & $O(N^4)$\\
\bottomrule
\end{tabular}
\end{center}
For $N\ge64$ we have
\begin{equation}\label{eq:quartic}
 N^4/4096<T_{\one}(N)\le T_{\perm}(N)\le 8N^4+N^2.
\end{equation}
\end{principal}

The quartic bounds follow from Sections~\ref{two} and~\ref{sec:fair}.
The other lower bounds use counters that allow the omitted residue to
vary by level (Section~\ref{sec:omitted}). For private coins and either
unrestricted shared model, width is
nondecreasing in $n$: set extra bits to zero and compose their kernels
with the next real transition or readout, separately for each seed.
Thus at $n=N^3$ even $W_{\priv}<N$ for all sufficiently large $N$.
Whether $T_{\com}/T_{\priv}$ stays bounded is open here. A bound on
$W_{\priv}/W_{\com}$ cannot by itself distinguish $N-1$ from $N$.

The gap persists even at lengths where a common order requires exactly
$N$ states. We give such a comparison for both the promised and the total
problems in Section~\ref{sec:correlated}. Section~\ref{sec:accuracy}
asks how many bits must choose the order as the required error falls.

\subsection{Comparison with earlier work}
Guha and McGregor~\cite{gm} separate random and adversarial stream orders
by the number of passes for exact selection in polylogarithmic space.
Chakrabarti, Cormode and McGregor~\cite{ccm} obtain lower bounds from
communication under random input partitions. Random arrival can reduce
one-pass space for labelled constraints, as in Max-DICUT~\cite{cgv,sssv}. Here each item is a single
bit, the promise and answer depend only on the total Hamming weight,
and we compare the widths at a common length. We permute input positions,
not the states of the program.

An OBDD is \emph{stable} when the transition matrices for zero and one
are the same at every level. See also the stable model in
\cite[Definition~8]{stable} and its treatment of total divisibility by a prime.
For $\PM_n^k$, Ablayev et al.~\cite[Theorems~1, 2 and~4]{agky} give an
exact quantum OBDD of width two and state width-$2^{k+1}$ lower bounds
for deterministic and stable bounded-error probabilistic OBDDs at
infinitely many lengths for each $k\ge0$.
See also Gainutdinova~\cite[Theorem~8]{gain14} and, for $k>0$,
\cite[Theorem~9]{gain}. Corollary~3 of~\cite{gain14}
uses the unqualified probabilistic classes to separate widths $2^k$
and $2^{k+1}$ on some member of the family. Excluding width $2^k$
does not exclude width $2^{k+1}-1$ for $k\ge1$.

Khadiev et al.~\cite[Lemma~2]{kh1} state a $k$-bit streaming lower bound
for $k=o(\log n)$. Their variant asks for the parity of $v$ when
$|x|=v2^k$ and $v\ge2$. The first version of~\cite{kh2} states a
$(k+1)$-bit streaming lower bound at infinitely many lengths
(Lemma~2). A whole-bit lower bound of this size alone does not separate
$2^{k+1}-1$ states from $2^{k+1}$. The revised Lemma~4 and its
counterpart in~\cite{kh0} concern automata using fewer than $k$ bits.
The simulation in Lemma~1 of these papers uses $w+\lceil\log_2 n\rceil$
bits for an identity-order OBDD of width $2^w$.

For the unary power-of-two promise, Ambainis and Yakary{\i}lmaz~\cite{ay}
give an exact two-state quantum automaton and a deterministic lower bound
of $N$ states. For the bounded-error unary problem see also
Rashid and Yakary{\i}lmaz~\cite[Theorem~9]{ry}. In that model a single
machine serves all lengths. Here the program can be chosen separately
at each length. Our sampling construction uses level-dependent transitions; the lower
bound allows arbitrary transitions at every level.

\section{A lower bound for a common order}\label{sec:signed}

A word of length $n$ in a given order can encode $\lfloor n/m\rfloor$
letters of $\Z_m$, each letter $x$ represented by $1^x0^{m-x}$. A whole
block acts as a single stochastic transition, with the same width at the
block boundaries. We can use this restriction against all programs in a
common order. If different seeds choose different orders, the restriction
would in general depend on the seed.

\subsection{A signed test for several residues}
Let $f$ be specified on $D\subseteq\Z_m$. We use a signed weight
$\sigma:\Z_m\to\R$ supported on $D$, with $\sum_r|\sigma(r)|=1$ and
$(2f(r)-1)\sigma(r)\ge0$ on $D$. For an integer $2\le L\le m$ require
\begin{equation}\label{eq:signed}
 \sum_{r\equiv c\pmod e}\sigma(r)=0
 \qquad(e\mid m,\ e<L,\ c\bmod e).
\end{equation}
The positive and negative parts each have mass $1/2$ by $e=1$.
Normalising either part gives a distribution of residues. No counter
modulo a divisor below $L$ distinguishes these two distributions. The
point of the next estimate is that it applies also to time-dependent
stochastic tables that do not represent modular counters.

\begin{proposition}[Common-order test]\label{prop:signed}
Suppose~\eqref{eq:signed} holds. Success at least $2/3$ at width
$2\le K<L$ in a common order implies
\begin{equation}\label{eq:finitewidth}
 \lfloor n/m\rfloor < 1000\,K^2 L/(L-K)+4.
\end{equation}
In particular, if $L=m$ and $n\ge m^3$ then $W_{\com}(f;n,m)>m/33$.
\end{proposition}

\begin{proof}
We adapt the character loss estimate for whole letters~\cite[Sections~3--4]{TwoSum}.
Write $b=\lfloor n/m\rfloor$, $T=K^2 L/(L-K)$. We can assume $b>2$.
Use independent uniform letters in the encoding above and pad with
zeros at the end. Fix the seed, folding the padding into the readout.
Let $A_i$ be the sum of the first $i$ letters and $U_i$ the state at
that cut. For a complex character $\chi$ of $\Z_m$ put
\[
 z_{i,u}(\chi)=\E[\chi(A_i)\ind_{U_i=u}],\quad
 \mathcal F=\{\chi:\operatorname{ord}\chi\ge L\},\quad
 B_i=\sum_{\chi\in\mathcal F,u}|z_{i,u}(\chi)|.
\]
Let $g(r)$ be the mean output sign, taking values $+1$ for acceptance
and $-1$ for rejection, conditional on $A_b=r$. The total is uniform,
so Fourier inversion gives
$\Pr(U_b=u\mid A_b=r)=\sum_\chi\overline{\chi(r)}z_{b,u}(\chi)$.
A character of order $e$ factors through reduction modulo $e$.
Consequently~\eqref{eq:signed} cancels every term outside $\mathcal F$.
Both the readout and the surviving multipliers have absolute value at
most one, whence
\begin{equation}\label{eq:signtest}
 \left|\sum_r\sigma(r) g(r)\right|\le B_b .
\end{equation}

\smallskip\noindent\textit{Loss in one row.}
At a fixed entering state let $P_v(X)$ be the chance of moving to $v$
for a uniform next letter $X$. Write $p_v=\E P_v(X)$,
$a_v(\chi)=\E[\chi(X)P_v(X)]$ and
\[
 \Delta_\chi=1-\sum_{p_v>0}|a_v(\chi)|^2/p_v .
\]
Then $\sum_v|a_v(\chi)|\le\sqrt{1-\Delta_\chi}$ by Cauchy--Schwarz,
and $\sum_\chi(1-\Delta_\chi)\le K$ by Parseval, since
$\sum_\chi|a_v(\chi)|^2=\E P_v(X)^2\le p_v$.
Sample a successor, then draw $X,X'$ independently from the letter law
conditional on this successor. We have
$2\Delta_\chi=\E|1-\chi(X-X')|^2$. Thus $\sqrt{\Delta}$ is invariant
under inversion and subadditive under multiplication, by the triangle
inequality in $L^2$.

Sort the losses on $\mathcal F$ increasingly. For $1\le j\le
\min\{K,|\mathcal F|\}$ let $S$ contain the first $j$ characters, their
inverses and the identity. Put $l=\lceil6K/j\rceil$. The product set
$S^l$ contains at least $\min\{L,2K\}$ points. Indeed the generated
subgroup has order at least $L$. If the set does not exhaust it, follow
a shortest path from the identity to a point outside $S^l$. Translates
of $S$ at vertices $0,3,6,\ldots\le l-1$ are disjoint by shortestness
and contained in $S^l$. They give at least $\lceil l/3\rceil(j+1)$
points. Each product has loss at most $l^2\Delta_{(j)}$. Comparing with
the average loss using Parseval, and using $l\le7K/j$, gives
\[
 l^2\Delta_{(j)}\ge 1-K/|S^l|\ge (L-K)/(2L),
 \qquad \Delta_{(j)}\ge j^2/(98T).
\]

\smallskip\noindent\textit{Accumulation over blocks.}
Reinstating the entering index gives
$z_{i+1,v}(\chi)=\sum_u z_{i,u}(\chi)a_{u,v}(\chi)$, so $B_i$ cannot
increase and $B_i\le|\mathcal F|$. Moreover $B_2\le K$: Parseval at
the fixed start gives $\sum_{\chi,u}|z_{1,u}(\chi)|^2\le1$.
At step two, $\sum_{\chi,u}(\sum_v|a_{u,v}(\chi)|)^2\le K^2$ by
Cauchy--Schwarz over $v$ and Parseval in each of the $K$ rows. Apply
Cauchy--Schwarz across $(\chi,u)$ in the recurrence.

For $i\ge2$ and $B_i>0$ choose $j=\lfloor B_i/2\rfloor+1$.
This is an admissible rank. Omit the $j-1$ cheapest characters in each
row separately. The omitted mass is at most $B_i/2$ in total because
$|z_{i,u}(\chi)|\le\Pr(U_i=u)$. Every remaining term loses at least the
fraction $j^2/(196T)$ by $1-\sqrt{1-\Delta}\ge\Delta/2$. Also applying
the estimate at $j=1$ without omissions gives
\[
 B_i-B_{i+1}\ge\max\{B_i^3/(1568T),\ B_i/(196T)\}.
\]
Until zero, which is absorbing, $B_i^{-2}$ increases by at least
$1/(784T)$ per step. After $\lceil784T\rceil$ steps beyond the first
two, $B_i\le1$. In another $\lceil216T\rceil$ steps it is at most
$\exp(-216/196)<1/3$. This would hold for every seed in~\eqref{eq:signtest}.
Yet after averaging the seed, success on every word makes the signed
sum at least $1/3$. The law used for each residue is independent of the
seed. This proves~\eqref{eq:finitewidth}.

At $n\ge m^3$ width one fails since every residue occurs and the witness
has both signs. If $2\le K\le m/33$ then $m\ge66$ and, for $L=m$,
$1000T+4\le(1000/1056)m^2+4<m^2$, a contradiction.
\end{proof}

\subsection{Applications of the test}
The corners in Theorem~\ref{th:total} carry the signed weight
$\sigma(a_J)=2^{-k}(-1)^{|J|}$, zero elsewhere, with $k$ now the number
of distinct prime factors. Every proper divisor of $m$ divides some
$m/p$, so toggling $p$ cancels the two masses within the same fibre.
Thus $L=m$ works for \emph{any} extension of the corner labels. This
proves the common-order lower bound in Theorem~\ref{th:total}.
For a primorial, two distinct residues differ modulo some prime factor.
Each such factor is $O(\log m)$: for $m=\prod_{p\le x}p$ the prime
number theorem gives $\log m\sim x$. Counting modulo the distinguishing
prime proves the assertion about pairs.

For PartialMOD the witness is $(\delta_0-\delta_{N/2})/2$; all proper
divisors of $N$ divide $N/2$. This gives the lower bound in~\eqref{eq:gap}.
At general length let $K=W_{\com}(n,N)$. If $2\le K\le N/2$,
\eqref{eq:finitewidth} implies $n/N<2000K^2+5<2002K^2$.
If $K=1$, only one answer can occur and $n<N/2$.
Together with the case $K>N/2$ this gives the lower estimate
in~\eqref{eq:fixed}.

\subsection{A biased counter}
Choose the least odd integer $q\ge 4\sqrt{3n/N}$. If $q\ge N$, use
the exact counter. Otherwise $q$ is invertible modulo $N$. Take $1\le h<N$ with $hq\equiv1\pmod N$
and set $a=(hq-1)/N$. On each one, add $a+B$ modulo $q$, with a fresh
Bernoulli variable $B$ of mean $1/N$. On zeros do nothing. View the
final counter divided by $q$ as a phase modulo one. On a word of
weight $w$, a real lift of this phase is $(aw+\sum_{i=1}^w B_i)/q$.
Its mean is $w(a+1/N)/q=hw/N$, and its variance is at most
$n/(Nq^2)$. Since $h$ is odd, the two promised phases are $0$
and $1/2$. Decoding by the nearer phase (ties arbitrary) can err
only if the lift differs from its mean by at least $1/4$. By
Chebyshev's inequality this has probability at most
$16n/(Nq^2)\le 1/3$. Thus $W_{\priv}\le\min\{N,q\}$, with
$q<4\sqrt{3n/N}+2$.

This proves the upper estimate in~\eqref{eq:fixed}. In fact
$W_{\priv}(n,N)\le311 W_{\com}(n,N)$. For $2\le K\le N/2$ the chosen
odd modulus is less than $\sqrt{48\cdot2002}\,K+2\le311K$; otherwise
the claim follows from exact counting or the single possible answer.

\section{One change of counter}\label{two}

We begin with the construction for PartialMOD. The same phase identity
will later be used at several scales. Here $N=2^d$ and the target weight
residues are $0$ and $N/2$.

\subsection{The table}
Fix an odd $q\ge17$ with $2q\le N$. Take $1\le h<N$ such that
$hq\equiv1\pmod N$ and put
\[
 r=q+(N\bmod q),\qquad a=(hq-1)/N,\qquad b=(ar+1)/q.
\]
These are integers since $ar\equiv aN\equiv-1\pmod q$. Also $h$ is
odd and $q\le r<2q$. In turns, the two frequencies satisfy
\begin{equation}\label{farey}
 \frac br-\frac aq=\frac1{qr},\qquad
 \frac hN=\frac aq+\frac rN\frac1{qr}.
\end{equation}

Take $t$ to be the nearest integer to $nr/N$. In the first $t$
positions start at zero and count $b$ per one modulo $r$. Convert the
residue $j$ to the nearest integer to $qj/r$ modulo $q$. Count $a$ per
one modulo $q$ on the remaining bits. Output one if the final phase in
turns is closer to $0$ than to $1/2$ on $\R/\Z$. Fix all ties in advance,
rounding upward at half-integers. The conversion fits into the next
transition, or into the readout if the second part is empty. An empty
first part starts the second counter at zero. The counters occupy
successive levels, so the width is at most $r$.

Fix a word of weight $w$. Let $X$ count the ones in the first part.
Before rounding, the deviation from the desired phase is
\begin{equation}\label{eq:phase}
 D=\frac{bX}r+\frac{a(w-X)}q-\frac{hw}N=\frac{X-wr/N}{qr}.
\end{equation}
Rounding adds an error $e$ with $|e|\le1/(2q)$, using a real lift
even when the integer $q$ represents zero. Since $h$ is odd, the ideal
phase is $0$ or $1/2$ on the promise. An error requires $|D+e|\ge1/4$
and in particular $|X-wr/N|\ge qr/8$. Only the subset in the first
part matters, not the order inside either part.

\subsection{Filling the first run}
The order has at most two increasing runs. The transition table changes modulus
at the same level $t$ on every word and for every seed. For a uniform
sample the cleanest tail bound is at an integral cut. For a short seed
we can round the cut, even when the length is not a power of two.

\begin{proposition}[Two selectors]\label{prop:seeds}
Suppose $n\ge N$ and $17\le q\le N/2$ is odd. For $t$ the nearest
integer to $nr/N$, the table above has the following error bounds on
each promised word:
\begin{equation}\label{eq:twobounds}
 \begin{array}{ll}
 2\exp(-Nq^2r/(32n)) & \text{for a uniform $t$-subset if $N\mid n$,}\\[2pt]
 64n/(Nq^2r) & \text{with $\lceil\log_2 n\rceil+d$ fair bits for every $n$.}
 \end{array}
\end{equation}
The second selector is computable in time polynomial in $n$.
\end{proposition}
\begin{proof}
For the first bound, since $N\mid n$, the cut is integral and $tw/n=wr/N$. For a uniform
$t$-subset, Hoeffding's bound as stated by Bardenet and Maillard~\cite[Prop.~1.2]{bm}
gives
$\Pr(|X-tw/n|\ge u)\le2\exp(-2u^2/t)$. For completeness, put $p=w/n$.
For $\lambda\ge0$, expansion of the product over the $t$ sampled bits
bounds $\E e^{\lambda X}$ by $(1+p(e^\lambda-1))^t$, since any $j$
specified draws are all ones with probability at most $p^j$. The logarithm
of the one-draw factor has second derivative at most $1/4$. Subtracting
its tangent at zero gives $\E e^{\lambda(X-tp)}\le e^{t\lambda^2/8}$.
Apply Markov's inequality at $\lambda=4u/t$ and repeat for zeros. Use
$u=qr/8$ to get the first estimate.

For the second bound put $u=\lceil\log_2 n\rceil$. Use the projected
affine family of Vadhan~\cite[Section~3.5.2, Theorem~3.26]{vadhan}.
Identify the $n$ positions with distinct elements of $\F_{2^u}$.
Fix a surjective binary linear map $L:\F_{2^u}\to\F_2^d$. Draw independent
uniform $\alpha\in\F_{2^u}$ and $v\in\F_2^d$. Interpret $H_i=L(\alpha i)+v$
as an integer in $[0,N-1]$. For $i\ne j$, the difference $L(\alpha(i-j))$
is uniform, and the translation makes $H_j$ uniform independently of that
difference. Thus each pair $H_i,H_j$ is independent.

Take the positions with $H_i<r$. If there are too many, delete excess
positions; if too few, insert missing positions. In both cases use increasing
index order. Read the repaired set increasingly and then its complement
increasingly. Let $D_1,D_0$ be the deviations of the original numbers of
selected ones and zeros from $pw,p(n-w)$, where $p=r/N$. If $X$ is the
new count of selected ones, then
\begin{equation}\label{eq:repair-basic}
 X-pw\ \text{lies between}\ D_1\ \text{and}\ (t-np)-D_0.
\end{equation}
Indeed the net change in the size of the set is $t-np-D_1-D_0$;
the change in the count has the same direction and no larger magnitude.
If both absolute deviations are below $qr/8$, the phase error including
rounding is below $1/8+1/(2qr)+1/(2q)<1/4$. Before repair the two
variances sum to $np(1-p)$. Chebyshev's inequality and a union bound give
$64np(1-p)/(qr)^2\le64n/(Nq^2r)$. No independence after repair is
asserted. A binary field representation can be found by enumerating
monic polynomials of degree $u$ and testing for factors of degree at
most $u/2$; even exhaustive search is polynomial in $n$.
\end{proof}

Take the least odd $q\ge\max\{17,(192n/N)^{1/3}\}$. Use the exact
counter if $2q>N$. For $n<N$ the promised zero residue occurs only on
the all-zero word, so two states suffice. Since $r\ge q$, the second
bound in~\eqref{eq:twobounds} gives for all $n\ge1$
\begin{equation}\label{all-lengths}
 W_{\perm}(n,N)\le W_{\one}(n,N)
 \le \min\{N,\max\{34,4+2(192n/N)^{1/3}\}\}.
\end{equation}
In particular at $n=N^3$ the selector uses at most $4d$ bits. Together
with Section~\ref{sec:signed} this proves Theorem~\ref{th:fixed}.
For $N\ge64$ take $n=N^4/4096$ and $q=N/2-1$. We have $n\ge N$,
$r=N/2+1<N$ and $q^2 r\ge N^3/16$, giving error at most $1/4$.
This proves the lower bound in~\eqref{eq:quartic}.

\section{Choosing a counter from a sorted sample}\label{sec:sparse}

For a nonconstant total predicate, multiplication by a unit modulo $m$
merely permutes the labels around the circle. Two adjacent residues in
the new order have opposite labels, so the minimum distance between the
two classes is only $1/m$ in turns. Instead of requiring one counter to
separate all such pairs, we arrange that each negative input can be
confused with a positive input by only a small fraction of the counters.
The table must choose among them without seeing the seed.

\begin{proposition}[Sparse sets of residues]\label{prop:sparse}
Let $n=m^3$ and $f=\ind_E$ for $E\subseteq\Z/m\Z$ with
$1\le s=|E|=m^{o(1)}$ as $m\to\infty$. Then
\[
 W_{\one}(f;n,m)=O\left(m^{2/3}\frac{(s\log m)^2}{\log(2s\log m)}\right).
\]
For all sufficiently large $m$ the order can be chosen with
$\lceil\log_2 n\rceil+2$ independent fair bits.
\end{proposition}

\subsection{Several counters with a common cut}
Put
\[
 T=256s\lceil\log_2m\rceil,\qquad
 \ell=\left\lceil\frac{64s\log m}{\log T}\right\rceil.
\]
We need $\ell$ pairwise coprime scales $c_0,\ldots,c_{\ell-1}$ in
$(\sqrt T,T]$, each coprime to $m$. For every prime $p\le T$ take its
largest power at most $T$. This power exceeds $\sqrt T$, since otherwise
multiplying it by $p$ would still give a power at most $T$. The product
of these powers is $\operatorname{lcm}(1,\ldots,T)\ge 2^T/(T+1)$.
Indeed, each $\binom Tj$ divides this least common multiple: in the
factorial formula for the exponent of $p$ each power $p^a\le T$
contributes
$\lfloor T/p^a\rfloor-\lfloor j/p^a\rfloor-\lfloor(T-j)/p^a\rfloor\in\{0,1\}$.
The largest coefficient is at least the average.

Discard the powers of primes dividing $m$. For primes up to $\sqrt T$
the loss in the base-two logarithm of the product is at most
$\sqrt T\log_2 T$; larger primes occur only to the first power and cost
at most $\log_2 m$ together. Thus the remaining logarithm is at least
\[
 T-\log_2(T+1)-\sqrt T\log_2 T-\log_2 m\ge T/2
\]
for large $m$, since $\log_2 m\le T/256$. This leaves at least
$T/(2\log_2 T)>64s\log m/\log T$ powers, enough to choose the scales.

Choose also an integer $Q$ coprime to $m$ in
$[64m^{2/3},128m^{2/3}]$. To see that one exists, write $k=\omega(m)$.
Ordering the distinct prime factors gives $m\ge(k+1)!$, so
$k=o(\log m)$ by considering the last half of the factors in the factorial.
By inclusion-exclusion, the number of choices in $(L,2L]$ for
$L=64m^{2/3}$ is at least
\[
 L\prod_{p\mid m}(1-1/p)-2^k\ge L2^{-k}-2^k>0
\]
for large $m$. Set
\[
 S=Q+(m\bmod Q),\qquad t=m^2 S.
\]
Thus $Q\le S<2Q$ and $t/n=S/m\le1/4$ for large $m$. For now read a
uniform $t$-subset of the positions in increasing order and then its
complement in increasing order.

For scale $c=c_i$ put $q=Qc$, $r=Sc$ and let $h=h_i$ be the inverse of
$q$ modulo $m$ in $\{1,\ldots,m-1\}$. Define
\[
 a=(hq-1)/m,\qquad b=(aS+1)/Q.
\]
Since $aS\equiv am\equiv-1\pmod Q$, both are integers. Now $bq-ar=c$
rather than one, so the identities corresponding to~\eqref{farey} are
\[
 \frac br-\frac aq=\frac1{QSc},\qquad
 \frac hm=\frac aq+\frac S m\frac1{QSc}.
\]
The mixing fraction $S/m$ is the same at every scale.

As in Section~\ref{two}, start at zero and add $b$ per one modulo $r$
through level $t$. Convert the residue $j$ to the nearest integer to $qj/r$
modulo $q$, rounding half-integers up, and add $a$ per remaining one
modulo $q$. Write $\theta_i$ for the final residue divided by $q$, in
turns, and $\norm{z}_{\R/\Z}=\min_{u\in\Z}|z-u|$. For a fixed word of
weight $w$ let $X$ count the selected ones. Before rounding, the analogue
of~\eqref{eq:phase} is
\[
 \frac{bX}r+\frac{a(w-X)}q-\frac{hw}m=\frac{X-Sw/m}{QSc}.
\]
Rounding changes the phase by at most $1/(2q)$, even when the rounded
integer $q$ represents zero. Thus
\[
 \norm{\theta_i-h_iw/m}_{\R/\Z}
 \le \frac1{c_i}\left(\frac{|X-Sw/m|}{QS}+\frac1{2Q}\right).
\]
Sorting the sample leaves $X$ unchanged. For its moments we can therefore
draw the $t$ positions successively without replacement. Each bit has
mean $w/n$ and variance at most $1/4$, and distinct draws have nonpositive
covariance. Thus $\E X=Sw/m$ and $\Var X\le t/4$. By Chebyshev's
inequality $|X-Sw/m|\le8\sqrt t$ with probability at least $1-1/256$.
On this event the expression in parentheses is at most
\[
 \frac{8m}{Q\sqrt S}+\frac1{2Q}\le\frac8{64^{3/2}}+\frac1{128}<\frac18
\]
for every counter simultaneously.

Counter $i$ accepts precisely when $\theta_i$ is within $1/(8c_i)$ of
$h_i e/m$ for some $e\in E$. On the preceding event all counters accept
a positive input. On the same event, for a fixed negative input the
triangle inequality confines false positives to indices in
\[
 F=\{i:\norm{h_i(w-e)/m}_{\R/\Z}\le 1/(4c_i)\text{ for some }e\in E\}.
\]
Fix $e$ and consider any index satisfying this inequality. There is an
integer $v\equiv h_i(w-e)\pmod m$ with $|c_i v|\le m/4$. But
$c_i v\equiv Q^{-1}(w-e)\pmod m$, so all these products represent the
same nonzero residue in $[-m/4,m/4]$. There is at most one such integer.
As the corresponding $c_i$ are pairwise coprime, their product divides
this integer and each exceeds $\sqrt T$. There are at most
$2\log m/\log T$ such indices for each $e$. In particular,
\begin{equation}\label{eq:sparse-bad}
 |F|\le 2s\log m/\log T\le\ell/32.
\end{equation}
Thus each word to be rejected has a small set $F$ fixed before sampling.

\subsection{An index from the two symbol counts}
The table chooses its index $I$ from a prefix of the sorted sample.
Unlike the total count $X$, this choice may depend on the arrangement of
the original word. We bound the probability of choosing an index in $F$
for each arrangement separately.

\begin{lemma}\label{lem:sorted}
Let $\ell,D_0,B,t$ be positive integers with $D_0\le B$ and
$4B\le t\le n/4$. Read a uniform $t$-subset of a fixed binary word of
length $n$ in increasing order of position. Call the first time both
symbols have been seen at least $B$ times the crossing. At a crossing
the symbol just read has count $B$; let $C\ge B$ be the other count and
set $I=C\bmod\ell$. For every $F\subseteq\{0,\ldots,\ell-1\}$,
\[
 \Pr(\text{crossing and }I\in F)\le
 \frac{|F|}{\ell}+\frac{20|F|}{\sqrt{D_0}}+
 \frac{20D_0}{\sqrt B}+\frac{32}t.
\]
\end{lemma}

\begin{proof}
We first bound a hypergeometric point probability. If $U$ counts the
marked elements in a uniform $k$-subset of $N$ elements, $1\le k\le N/2$, then
\begin{equation}\label{eq:sparse-atom}
 \Pr(U=u)\le\frac{10}{\sqrt{\min\{u,k-u\}}}\qquad (0<u<k).
\end{equation}
Indeed, include elements independently with probability $p=k/N$ and
condition on exactly $k$ inclusions. For $v\ge1$ the mass at $v$ of a
binomial variable with $a$ trials and parameter $p\le1/2$ is at most
$1/\sqrt v$. To see this for $a\ge2v$, maximize over the parameter,
obtaining $z=v/a$. Integrating the generating polynomial times
$e^{-ivy}$ on the unit circle bounds the mass by
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}|1-z+ze^{iy}|^a\,dy
 \le\frac1{2\pi}\int_{\R}e^{-2az(1-z)y^2/\pi^2}\,dy
 =\sqrt{\frac{\pi}{8az(1-z)}}<\frac1{\sqrt v},
\]
since $1-\cos y\ge2y^2/\pi^2$ for $|y|\le\pi$. For $v\le a<2v$ the
maximum is at $1/2$, and $2^{-a}\binom av$ is nondecreasing up to
$a=2v$ by consecutive ratios. For $a<v$ the mass vanishes.

The total number of inclusions has mean $k$, variance at most $k$ and
mode $k$ by consecutive ratios. Its mass at $k$ is at least
$3/(20\sqrt k)$: the interval of radius $2\sqrt k$ about $k$ carries
at least $3/4$ of the probability on at most $5\sqrt k$ integers.
Before conditioning, the counts in the marked and unmarked sets are
independent binomials. Their joint mass at $(u,k-u)$ is at most
$1/\sqrt{u(k-u)}$. Dividing by the lower bound at $k$ gives
\eqref{eq:sparse-atom}, since $k/(u(k-u))\le2/\min\{u,k-u\}$.

Now fix a symbol $a$. If its $B$th selected occurrence exists, let $j$
be its position in the original word, numbered from one. Condition only
on this position. Of the $h$ occurrences of $a$ through $j$, the sample
contains $j$ and exactly $B-1$ earlier ones. Every choice of the other
$k=t-B$ selections among the remaining $N=n-h$ positions has the same
$\binom{h-1}{B-1}$ completions. Thus the number $U$ of selected opposite
symbols before $j$ has conditional masses
\[
 p_j(u)=\frac{\binom{j-h}{u}\binom{n-j}{k-u}}{\binom{N}{k}}.
\]
Crossing on symbol $a$ is now equivalent to $U\ge B$, in which case
$C=U$.

For $N\ge2k$ restrict $p_j$ to $B\le u\le k-D_0$. Its maximum there
is at most $10/\sqrt{D_0}$ by~\eqref{eq:sparse-atom}. It is unimodal:
its positive support is an interval and there the successive ratios
\[
 \frac{p_j(u+1)}{p_j(u)}=
 \frac{(j-h-u)(k-u)}{(u+1)(n-j-k+u+1)}
\]
are nonincreasing. In any interval of integers the number with residues
in $F$ exceeds the fraction $|F|/\ell$ of its size by at most $|F|$,
by splitting off complete periods. Apply this to the sets on which the
restricted mass is above a given level, and integrate from zero to the
maximum. The mass on the specified residues is at most $|F|/\ell$ times
the restricted mass plus $10|F|/\sqrt{D_0}$.

We bound the two omitted cases without conditioning on $j$. If $N<2k$,
then $h>n-2t$. At most $B$ of the first $n-2t$ occurrences of $a$ were
selected, and these occurrences must exist. The number selected in this
fixed set has mean $t(n-2t)/n\ge t/2$ and variance at most $t$. Since
$B\le t/4$, Chebyshev's inequality bounds this probability by $16/t$.
If $U>k-D_0$, the total selected count of $a$ lies between $B$ and
$B+D_0-1$. In this interval both symbol counts are at least $B$, so
\eqref{eq:sparse-atom} for the full sample bounds its probability by
$10D_0/\sqrt B$.

Weight the conditional bounds by the probabilities of the respective
positions $j$, whose sum is at most one for each symbol. Then add the
unconditional bounds and sum over the two symbols. Since their crossing
events are disjoint, the proportional terms together contribute at most
$|F|/\ell$. This gives the stated inequality.
\end{proof}

\subsection{The table and the short list of orders}
\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
Fix a positive integer $H$ with $40/H<1/32$ and put
\[
 D_0=(H\ell)^2,\qquad B=(H D_0)^2,\qquad R=\lceil 2Bn/t\rceil.
\]
Both $T$ and $\ell$ tend to infinity and are $m^{o(1)}$. Hence
$B=H^6\ell^4=m^{o(1)}$ and $4B\le t\le n/4$ for large $m$.

Until the crossing of Lemma~\ref{lem:sorted}, store the smaller count
and its symbol, recording symbol zero at a tie. This takes $2B$ states,
with a fixed initial state. The level gives the sum of the counts, so each
transition can recover both counts, update them and detect the crossing.
At that step compute $I$ from the updated counts. Let $z$ be the number
of ones through the crossing bit. Enter the counter of scale $c_I$ at
$bz\bmod r$, using $b,r$ for that scale. This gives exactly the state it
would have reached by running from the start. Continue it through level
$t$, folding the conversion into the first suffix transition. The disjoint
state sets for all choices together
cost at most $\sum_i S c_i\le\ell S T$ at any level. Neither the seed nor
the original coordinate of any bit is used by the table.

If no crossing occurs by level $t$, keep counting the same symbol stored
at that level through the suffix, with overflow at $R+1$. This uses
$2(R+2)$ states. Without overflow the final count and $n$ determine $w$
exactly; on overflow output zero. For either symbol whose full count
exceeds $R$, the selected count has mean $\mu>2B$ and variance at most
$\mu$ by nonpositive covariance of the inclusion indicators. Its chance
of being below $B$ is at most $4/\mu<2/B$ by Chebyshev's inequality.
Summing over the two symbols gives
$\Pr(\text{no crossing and error})\le4/B$.

Take $F=\varnothing$ on a positive input. By the simultaneous phase
estimate, an error at a crossing requires either $|X-Sw/m|>8\sqrt t$
or $I\in F$. Consequently~\eqref{eq:sparse-bad} and Lemma~\ref{lem:sorted}
bound the total error on each fixed word by
\[
 \frac1{256}+\frac1{32}+\frac{40}H+\frac{32}t+\frac4B<\frac1{10}
\]
for large $m$. No independence between $I$ and $X$ is needed. Since
$R=O(Bm^{1/3})$, the width is at most
\[
 \ell S T+2B+2(R+2)=O(m^{2/3}T\ell).
\]
This gives the claimed bound since $T=O(s\log m)$ and
$\ell=O(s\log m/\log(2s\log m))$.

To reduce the randomness, use the sampling argument of Newman~\cite{newman}
in the multiplicative form of Lalonde, Mande and de Wolf~\cite[Theorem~1.6
and Section~3]{lmw}. Here the tests are the individual words, and the
sampled objects are orders. Draw $J=2^{\lceil\log_2 n\rceil+2}$ orders
independently by the sorted subset rule. For each word its number $Y$ of
failures satisfies $\E 4^Y\le(1+3/10)^J$. Markov's inequality and a union
bound over all words show that the probability of at least $J/3$ failures
on some word is at most
\[
 2^n\left(\frac{13/10}{4^{1/3}}\right)^J<1,
\]
since $J\ge4n$ and $(13/10)^{12}<32$. Fix a successful list, allowing
repetitions. A uniform index uses $\lceil\log_2 n\rceil+2$ fair bits,
within the budget for $m\ge3$. The list is nonuniform and external to
the table. Its existence gives no efficient order generator.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{th:total}]
For $f_m$ the positive set consists of $2^{\omega(m)-1}=m^{o(1)}$
residues. Proposition~\ref{prop:sparse} gives width at most $m^{2/3+o(1)}$.
For a prime power this is divisibility, and $s=1$ gives the sharper
bound $O(m^{2/3}\log^2 m/\log\log m)$. For the balanced completion when
$2\parallel m$, take $E$ to be the set where the prescribed answer
differs from parity. Only the $2^{\omega(m)}$ corners can contribute.
Run the test for $E$ in product with an exact parity bit and add their
answers modulo two. This at most doubles the width, without changing
the orders or the error. If $E$ is empty, parity alone suffices.

These examples also have width at most $m^{2/3+o(1)}$ with
$\lceil\log_2 n\rceil+2$ fair bits whenever $m\mid n$ and
$n/m^3=\Theta((1+\log m)^{3/2})$. Indeed, use $L=64(n/m)^{1/3}$ in the
choice of $Q$ and take the integer cut $t=nS/m$. The phase estimate now
uses $8\sqrt{n/m}/(Q\sqrt S)\le8/64^{3/2}$. We still have
$4B\le t\le n/4$ for large $m$, and $S=m^{2/3+o(1)}$ gives
$R=\lceil 2Bm/S\rceil=m^{1/3+o(1)}$. The same state count and list
argument apply.
\end{proof}

\section{Full width and the choice of input law}\label{sec:loss}

The length bound~\eqref{eq:finitewidth} detects the cost of a common
order at $m^3$. For $K=m-1$ it excludes programs only at the scale
$m^4$. To distinguish the last two widths sooner we will test several
cuts in each block. The distinction between the order models will enter
through the law of the bits between cuts.

Write $A=|x|\bmod m$,
representing residues by $0,\ldots,m-1$. We will use different input
laws for the two order models. Each law must be common to \emph{all}
seeds under consideration. It is crucial to compute the posteriors
under the original law, before conditioning on the promise.

We analyse a private program without conditioning on its coins. In the
shared models we first fix the seed. Let $R$ act on $\R^m$ by
$(Rv)_r=v_{r-1}$, with indices in $\Z_m$. At a cut let $S$ be the
retained state, $U$ the residue of the weight read so far, and
$V=v_S$ the random probability vector given by $v_s=\Law(U\mid S=s)$.

\begin{lemma}[Loss identity]\label{lem:loss}
Consider a block independent of the preceding bits and coins, with
weight residue $J$. Use primes for the state and posterior at the end
of the block. For any linear $P$ commuting with $R$, put $Z=PV$ and
$Z'=PV'$. Then
\begin{equation}\label{eq:loss}
 Z'=\E[R^J Z\mid S'],\qquad
 \E\norm Z_2^2-\E\norm{Z'}_2^2=\E\norm{R^JZ-Z'}_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
Conditional on $S$ and the entire block, the new residue has law $R^JV$.
Given $S$ and the block, the exit state $S'$ depends only on fresh
independent coins, so conditioning further on $S'$ leaves this law
unchanged. Taking conditional expectation given $S'$ and applying $P$
gives the first identity. The second follows by orthogonality of $R$ and
the Pythagorean identity for conditional expectation.
\end{proof}

\subsection{Separating all rotations}
Take a signed weight satisfying~\eqref{eq:signed} at $L=m$ and define
\[
 (P v)(c)=\sum_{r\in\Z_m}\sigma(r)v(r+c).
\]
This map commutes with $R$. For $z=Pv$, $v$ a probability vector, write
$u=\norm z_2^2$ and $M=\norm z_\infty$. Then $\norm z_1\le1$ and
$u\le M$. For PartialMOD the map is $(I-R^{N/2})/2$.

\begin{lemma}[Rotation distance]\label{lem:sep}
For $h\ne0$ in $\Z_m$,
\[
 \norm{z-R^hz}_2\ge\max\{4\sqrt u/m,\ c u^{3/2}\},
\]
where $c=1$ in general and $c=2$ for the PartialMOD witness.
\end{lemma}
\begin{proof}
The cycles of translation by $h$ are residue classes modulo the proper
divisor $\gcd(h,m)$. The coordinates of $z$ sum to zero on each cycle:
in the sum defining $P$, the coefficient of $\sigma(r)$ after summing
over a cycle depends only on that class of $r$. On a cycle of length
$\ell$ every nonconstant Fourier mode of $I-R^h$ has eigenvalue of
absolute value at least $2\sin(\pi/\ell)\ge4/\ell\ge4/m$.
This proves the first estimate.

If $u>0$, the cycle containing an entry of magnitude $M$ contains an
entry of the opposite sign. For PartialMOD, the cycle even contains its
negative, since $N/2$ belongs to the subgroup generated by any nonzero
$h$ and $R^{N/2}z=-z$. The total variation of $x|x|$ around this cycle
is therefore at least $2cM^2$. By Cauchy--Schwarz,
\[
 2cM^2\le\sum_i (|z_i|+|z_{i+h}|)|z_i-z_{i+h}|
 \le 2\sqrt u\,\norm{z-R^hz}_2.
\]
Use $M\ge u$ for the second estimate. At $u=0$ both bounds are immediate.
\end{proof}

\subsection{Prediction at a cut}
Write $E=\E\norm Z_2^2$. Give the decoder the state and the entire
unread suffix, assumed independent of the past under the original law.
If the suffix residue $B$ is uniform then $A$ is uniform. Weight the
original distribution by $m|\sigma(A)|$ to obtain a probability law
supported on promised inputs. Given state and suffix under the original
law, the difference of the two resulting label masses before
normalisation is $m\sum_r\sigma(r)V_{r-B}=m Z(-B)$. Their sum has
mean one. Since the maximum of two numbers is half their sum plus half
their absolute difference, the advantage on the weighted law is at most
\begin{equation}\label{eq:last}
 \tfrac12\E\norm Z_1\le\tfrac12\sqrt{mE}.
\end{equation}
For PartialMOD this is conditioning on the two promised residues.
Neither this reweighting nor the experiment itself may depend on the
seed. The bound then averages over seeds; a worst-word guarantee holds
also on this distribution.

For the fair-bit experiment below, we need a slightly different estimate.
With $m=N$ and $D=\{0,N/2\}$, the two masses before conditioning on the
promise are $V_{-B}$ and $V_{N/2-B}$. The same calculation and
Cauchy--Schwarz bound the conditional advantage by
\begin{equation}\label{eq:nonuniform}
 \frac{\E|Z(-B)|}{\Prb(A\in D)}
 \le\frac{\sqrt{E\max_b\Prb(B=b)}}{\Prb(A\in D)}
\end{equation}
when the denominator is positive.

\begin{lemma}[Fair bits]\label{lem:mix}
For $x>0$ write
$\eta_m(x)=2\sum_{j\ge1}\exp(-x\pi^2j^2/(2m^2))$.
For the residue $J$ of the weight of $\ell\ge1$ independent fair bits,
\[
 \max_{c\in\Z_m}|m\Prb(J=c)-1|\le\eta_m(\ell).
\]
In particular $\eta_m(m^2)<1/50$.
\end{lemma}
\begin{proof}
Fourier inversion on $\Z_m$ bounds the left side by
$\sum_{j=1}^{m-1}|\cos(\pi j/m)|^\ell$.
Pair reflected frequencies and use $\cos u\le\exp(-u^2/2)$ for
$0\le u\le\pi/2$, obtained by integrating $\tan u\ge u$.
At $\ell=m^2$, the inequality $j^2\ge j$ gives the bound
$2/(\exp(\pi^2/2)-1)<1/50$.
\end{proof}

For PartialMOD under independent fair bits, if at least $m^2$ bits remain then
$\max_b\Prb(B=b)\le1.02/m$ and $\Prb(A\in D)\ge1.96/m$. Thus
\eqref{eq:nonuniform} gives advantage at most $(\sqrt{1.02}/1.96)\sqrt{mE}$.

\subsection{Hitting a missed rotation}\label{sec:missing}
For now take $m=N$ and the PartialMOD witness. Fix any seed.
To force loss in a short block, we test several intermediate cuts
rather than just the exit. A checkpoint state need not determine the
law of the remaining bits. We keep track of exactly which extra random
variables from the test distribution determine that law.

At selected checkpoints $i$ let $J_i\in\Z_N$ be the residue of the
weight read in this block so far, and let $S_i$ be the current state. The input experiment can reveal auxiliary random
variables to the analyst, never to the program. Let $\mathcal F_i$ be generated by the entrance state, the past bits and coins and the auxiliary
variables revealed so far. Each new block, including its auxiliary draws,
is independent of the past before its start. We require that the law of future bits given
this history depend only on a specified tuple $C_i$ of revealed
auxiliary variables of this block. Thus the joint law of $(J_i,C_i)_i$
is independent of the entrance state. With independent bits $C_i$ is empty.

\begin{lemma}[Checkpoint loss]\label{missing}
Suppose that for every family of measurable targets $h_i(C_i)\in\Z_N$
the probability of at least one hit $J_i=h_i(C_i)$ is at least $p$.
For $K<N$ the entrance and exit energies satisfy, with $\alpha=p/4$,
\[
 E-E'\ge \max\{16\alpha E/N^2,4\alpha E^3\}.
\]
\end{lemma}
\begin{proof}
Fix an entrance state of positive mass, so $Z=z$ is fixed. Keep the exit
map $y\mapsto Z'(y)$ from the full experiment, extending it arbitrarily
on unreachable states. For each checkpoint state $y$ define the centre
\[
 c_{i,y}(C_i)=\E_{\rm cont}\big[R^{-(J-J_i)}Z'(S')\big].
\]
This expectation starts the continuation at $y$ with the remaining input
law specified by $C_i$ and fresh program coins. It uses no other part of
the history. In particular, the centres are defined even for states not
reached on that history. By Jensen's inequality and rotation invariance,
\[
 \E[\norm{R^Jz-Z'}_2^2\mid\mathcal F_i]
     \ge \norm{R^{J_i}z-c_{i,S_i}(C_i)}_2^2.
\]
For $u=\norm z_2^2$ put $s=\max\{4\sqrt u/N,2u^{3/2}\}$.
When $z\ne0$, the $N$ open balls of radius $s/2$ around its rotations
are disjoint by Lemma~\ref{lem:sep}. At most $K$ of them contain a
centre. Take $h_i$ to be the first missed index, in a fixed ordering.
This target depends on $z$ and $C_i$, not the realised state $S_i$.
The choice is measurable by finite comparison. The event that the first
hit occurs at $i$ belongs to $\mathcal F_i$. On this event the conditional
loss is at least $s^2/4$. Summing over the disjoint first-hit events gives
expected loss at least $ps^2/4$ at this entrance, also true when $z=0$.
Average over entrance states in~\eqref{eq:loss} and use $\E u^3\ge E^3$.
\end{proof}

Assume $p>0$. After $\lceil N^2/(8\alpha)\rceil$ such blocks $E\le1/N$: while the
energy is positive, its inverse square increases by at least $8\alpha$
per block by $(1-x)^{-2}\ge1+2x$ for $0\le x<1$, and zero is absorbing. After $j$ further blocks,
\begin{equation}\label{decay}
 E\le N^{-1}\exp(-16\alpha j/N^2).
\end{equation}

\subsection{A correlated test for a common order}\label{sec:correlated}
Set $\alpha_*=(388(d+1)^{3/2})^{-1}$ and
\begin{equation}\label{same}
 n_*=(2N-1)\left(\left\lceil\frac{N^2}{8\alpha_*}\right\rceil+
                 \left\lceil\frac{N^2}{4\alpha_*}\right\rceil\right)+N-1,
 \qquad n_\circ=2^{\lceil\log_2 n_*\rceil}.
\end{equation}

\begin{proposition}[Separation at full common-order width]\label{order}
For $N=2^d\ge4$, the common-order width of PartialMOD is $N$ at every
$n\ge n_*$. At $n=n_*$ and at $n=n_\circ$ the order-only width is
$O(N^{2/3}\sqrt d)$. For each total family in Theorem~\ref{th:total}
there is a length $n=\Theta(m^3(1+\log m)^{3/2})$ with common-order
width exactly $m$ and order-only width at most $m^{2/3+o(1)}$.
\end{proposition}

We use overlapping dyadic intervals. First consider PartialMOD and put
$Q=d+1$.
Generate the bits in the common reading order.
A block begins with $1^{A_0}0^{N-1-A_0}$ for an independent uniform
$A_0\in\{0,\ldots,N-1\}$. The next $N$ bits are $X_1,\ldots,X_N$.
For every dyadic interval $I$ of these $N$ positions, including the
root and leaves, draw independent $U_I$ uniformly on $[-1,1]$. Given
them the bits are independent with
\[
 \Pr(X_a=1\mid U)=g\left(Q^{-1/2}\sum_{I\ni a} U_I\right),
 \qquad g(x)=(1+e^{-x})^{-1}.
\]
Observe cuts $i=0,\ldots,N-1$ after the initial segment and $i$ further
bits. Reveal $U_I$ when the first bit of $I$ is read. The remaining law
then depends on the history only via the crossing tuple
$C_i=(U_I:\min I\le i<\max I)$. Variables of completed intervals do not
enter future probabilities; those of unstarted intervals are independent
of the history.

\begin{lemma}[Point masses]\label{atom}
Let $B$ be a dyadic interval of length $l$, $W=\sum_{a\in B}X_a$, and
$U_{-B}$ all interval variables other than $U_B$. Then
\[
 \E\max_v\Pr(W=v\mid U_{-B})\le 12\sqrt Q/l.
\]
\end{lemma}
\begin{proof}
Fix $U_{-B}$ and vary $t=U_B$. For $a\in B$ write
$p_a(t)=g(x_a+t/\sqrt Q)$ and $m_a=\min_{|t|\le1}p'_a(t)>0$.
Differentiating the finite product law, the tail
$F_v(t)=\Pr_t(W\ge v)$ satisfies
\[
 F'_v(t)=\sum_{a\in B}p'_a(t)\Pr_t(W-X_a=v-1).
\]
Since $W=v$ implies $W-X_a\in\{v-1,v\}$,
$F'_v+F'_{v+1}\ge(\sum_a m_a)\Pr_t(W=v)$. Integrating over $[-1,1]$
and dividing by two shows
\[
 \max_v\Pr(W=v\mid U_{-B})\le(\textstyle\sum_a m_a)^{-1}
 \le l^{-2}\sum_a m_a^{-1}.
\]
Now $m_a^{-1}\le\sqrt Q[2+e(e^{x_a}+e^{-x_a})]$.
Each $x_a$ is the sum of $Q-1$ independent centred uniforms scaled by
$Q^{-1/2}$. Convexity gives
$\E e^{\pm x_a}\le\cosh(1/\sqrt Q)^{Q-1}\le e^{1/2}$,
where $\cosh y\le e^{y^2/2}$ follows termwise. Use $2+2e^{3/2}<12$.
\end{proof}

For arbitrary targets in Lemma~\ref{missing} let $H$ count hits.
The independent uniform $A_0$ gives $\E H=1$. For $i<j$, put $s=j-i$.
The interval $(i,j]$ contains a dyadic $B$ of length $l\ge s/4$:
use a singleton for $s=1$ and size $2^{\lfloor\log_2 s\rfloor-1}$
otherwise. Neither target uses $U_B$. Integrating out $A_0$ first, the
probability of both hits is
\[
 N^{-1}\Pr\left(\sum_{i<a\le j}X_a\equiv h_j(C_j)-h_i(C_i)\pmod N\right).
\]
After conditioning on $U_{-B}$ and the $X$ bits outside $B$, the
congruence allows at most one
value of $W$ since $l<N$. The outside bits do not change its conditional
law. Lemma~\ref{atom} bounds the pair probability by
$48\sqrt Q/(Ns)$ after averaging. Summing over pairs and applying
Cauchy--Schwarz gives
\[
 \E H^2\le1+96\sqrt Q(1+\log N)\le97Q^{3/2},\qquad
 \Pr(H>0)\ge(97Q^{3/2})^{-1}.
\]

\begin{proof}[Proof of Proposition~\ref{order}]
Lemma~\ref{missing} applies with $\alpha=\alpha_*$ from
\eqref{same}. Use the two indicated numbers of blocks for the two
stages of decay in~\eqref{decay}. Reserve an independent uniform residue
in the last $N-1$ bits by the same rule as for $A_0$, padding any extra
positions with zeros. Since $E\le e^{-4}/N$ before this suffix,
\eqref{eq:last} bounds the advantage by $e^{-2}/2<1/6$. This law depends
on the common order but not the seed. It rules out width $K<N$ for
every $n\ge n_*$ in both fixed-order models.
The order-only comparisons follow from~\eqref{all-lengths} since
$n_*\le n_\circ<2n_*=O(N^3 d^{3/2})$.

For the total functions put $h=\lfloor\log_2 m\rfloor$, $l_0=2^h$ and
$Q=h+1$. In each block encode a uniform initial residue using $m-1$
bits and then use $l_0$ biased bits with the dyadic intervals on this
shorter range. For hits at the $l_0$ cuts, $\E H=l_0/m$. At lag
$j<l_0$ the dyadic subinterval used in Lemma~\ref{atom} has length
less than $m$, so the same pair estimate gives
\[
 \E H^2\le (l_0/m)\left[1+96\sqrt Q(1+\log l_0)\right]
 \le 97(l_0/m)Q^{3/2}.
\]
Since $l_0/m>1/2$, we can take $p=1/(194Q^{3/2})$.
For the signed corner witness, use open balls of radius $u^{3/2}/2$
in the proof of Lemma~\ref{missing}, as justified by Lemma~\ref{lem:sep}.
Now $E-E'\ge pE^3/4$ and the inverse square grows by at least $p/2$.
After $\lceil512m^2/p\rceil$ blocks $E\le1/(16m)$. Encode an independent
uniform residue in the last $m-1$ bits in unary. This gives success at most
$5/8$ under the signed test by~\eqref{eq:last}. This excludes all
widths below $m$ once
\[
 n\ge(m-1+l_0)\lceil512m^2/p\rceil+m-1 .
\]
Use zero padding if necessary. Choose the least multiple of $m$ at least
this large. The last construction in Section~\ref{sec:sparse} applies,
while exact counting always uses $m$ states.
\end{proof}

\subsection{An order-independent test}\label{sec:fair}
Use independent fair bits. Their law is unchanged by any fixed
permutation, as is the law conditioned on the promise. For the
residue $J_i$ of $i$ fair bits put $b_i=\max_r|\Pr(J_i=r)-1/N|$.
By Lemma~\ref{lem:mix}, $Nb_i<0.02$ for $i\ge N^2$ and
\[
 \sum_{i\ge1} b_i\le\frac{2}{N}\sum_{l\ge1}
       \frac1{\exp(\pi^2 l^2/(2N^2))-1}
 \le\frac{4N}{\pi^2}\sum_{l\ge1}l^{-2}\le N.
\]

In a block of $4N^2$ bits observe every positive time. For any fixed
sequence of targets, the expected number of hits is at least
$4N^2/N-\sum_{i\ge1}b_i\ge3N$.
Given the time of the first hit, subsequent increments are independent
fair bits. The conditional expected total number of hits is at most
$1+4N+\sum_i b_i\le1+5N$. Thus the probability of a hit is at least
$3N/(1+5N)\ge1/2$. In Lemma~\ref{missing} use $\alpha=1/8$.
After $N^2/2$ blocks the inverse-square estimate gives $E\le\sqrt{2}/N$.
After $3N^2/2$ further blocks the linear estimate gives
$E\le\sqrt{2}\,e^{-3}/N$. With at least $N^2$ suffix bits,
\eqref{eq:nonuniform} bounds the advantage by
$2^{1/4}\sqrt{1.02}\,e^{-3/2}/1.96<1/6$.
These bounds hold for every seed under one test. We have used $2N^2$
blocks before the suffix, so
\[
 T_{\perm}(N)\le8N^4+N^2.
\]
This completes~\eqref{eq:quartic}. If we take $j\ge0$ additional
blocks before the suffix, the linear estimate contributes a further
factor $\exp(-2j/N^2)$ to the energy. Thus for any $K<N$,
\begin{equation}\label{eq:fair-adv}
 n\ge8N^4+N^2+4jN^2\quad\Longrightarrow\quad
 \text{worst-case advantage}\le 0.15\exp(-j/N^2).
\end{equation}
In particular, for $0<\varepsilon\le1/2$ take
$j=\lceil N^2\log(1/\varepsilon)\rceil$. The right side is then strictly
less than $\varepsilon$. The exact counter is optimal even with a
seed-dependent order as soon as
\[
 n\ge 8N^4+5N^2+4N^4\log(1/\varepsilon).
\]
For fixed $N$ this applies eventually to any prescribed sequence
$0<\varepsilon_n\le1/2$ with $\log(1/\varepsilon_n)=o(n)$.
This proves the fixed-margin assertion of Theorem~\ref{th:agky}
for $N\ge4$. For $N=2$ the word parity is nonconstant at every positive
length, so a single state fails and two states suffice.

\subsection{Relative entropy of a hard input law}\label{sec:asymmetry}
An exchangeable law on words is invariant under every permutation.
It is uniform on each Hamming layer of positive probability. Write
$\KL(P\Vert S)=\sum_{x:P(x)>0}P(x)\log(P(x)/S(x))$, with value infinity
if $P$ is not absolutely continuous with respect to $S$.

\begin{proposition}\label{prop:entropy}
Let $n=2^m\ge N=2^d\ge64$ and fix one reading order. Suppose $P$ is a
law on promised words under which \emph{every deterministic program of
width less than $N$ in this order} has average success at most $2/3$.
Then for every exchangeable law $S$ on promised words,
\begin{equation}\label{eq:entropy}
 \KL(P\Vert S)\ge \frac{N^4}{1536n}-\frac43\log 2.
\end{equation}
In particular $S$ may be the law obtained by uniformly permuting the
coordinates of a sample from $P$.
\end{proposition}
\begin{proof}
Use the fixed table from Section~\ref{two} in the given order with
$q=N/2-1$, $r=N/2+1$. Let $F$ be its error event. By the hypothesis,
$p=P(F)\ge1/3$. Under $S$, conditional on any weight of positive mass,
the first $t$ bits are sampled without replacement. Thus the first
bound in~\eqref{eq:twobounds} and $q^2r\ge N^3/16$ give
$s=S(F)\le2\exp(-N^4/(512n))$.

We may assume $P\ll S$, so $s>0$. If $s=1$ then $p=1$; the right
side of~\eqref{eq:entropy} is nonpositive and the claim follows from
nonnegativity of relative entropy. Otherwise the log-sum inequality on
$F$ and its complement gives, with the convention $0\log 0=0$,
\[
 \KL(P\Vert S)\ge p\log\frac{p}{s}+(1-p)\log\frac{1-p}{1-s}
 \ge p\log(1/s)-\log 2\ge\tfrac13\log(1/s)-\log 2.
\]
The last inequality uses $\log(1/s)\ge0$ before substituting the upper
bound on $s$. This proves~\eqref{eq:entropy}.
\end{proof}

At $n_\circ$ the test in Section~\ref{sec:correlated}, conditioned on
the promise, supplies such a $P$ for each fixed order. The divergence
from \emph{every} exchangeable $S$ is then $\Omega(N/d^{3/2})$ nats.
For general lengths in Proposition~\ref{prop:entropy} the conclusion
is conditional on the stated hardness hypothesis.

\subsection{When the advantage may vanish}\label{sec:point}
The fair-bit bound does not exclude an arbitrarily small positive advantage. Here is the
remaining assertion of Theorem~\ref{th:agky}. Take $N=2^{k+1}$ with
$k\ge1$, $n\ge2N-1$, and require only that every promised input have
success strictly above $1/2$.

Width one fails. With a shared seed, draw a uniform template in
$\{0,1\}^n$ and store just whether the word still agrees with it. On a
match give the template's prescribed answer if defined; otherwise guess
fairly. This has success $1/2+2^{-n-1}$ in a common order. It uses the
seed to choose transitions, so it is not an order-only construction.

In a two-state private program, let $p(w)$ be the probability of state
one after a prefix $w$ in reading order. Each bit acts by an affine
map of this number. At either cut $i=N-1,N$, every residue occurs as a
prefix and as a suffix. For each $r$, use the same suffix of weight
$-r$ modulo $N$ on every prefix of residue $r$ or $r+N/2$. The final
probability of acceptance is affine in $p(w)$ and must put the two
classes strictly on opposite sides of $1/2$. The difference $p(w)-p(w')$
for prefixes of these two respective residues has a constant nonzero
sign $s_i(r)$.

Let $b_0,b_1$ be the two slopes at the intervening level. Neither can
vanish by separation at the second cut. Hence
\[
 s_N(r+x)=\operatorname{sgn}(b_x)s_{N-1}(r),\quad x=0,1.
\]
Thus $s_N$ is constant or alternates on consecutive residues. Either way
$s_N(r+N/2)=s_N(r)$ since $N/2$ is even, whereas interchanging the two
classes must reverse the sign.

\smallskip\noindent\textit{Sufficiency at private width three.}
The upper bound also follows by specialising the unary construction of
Naumovs, Dimitrijevs and Yakary{\i}lmaz~\cite[Sec.~8, p.~10]{ndy}.
In their notation take $x=\sin^2(\pi/(3N))$, square the stochastic
transition of $Q'_x$ on a one, skip zeros and complement the accepting
set. Indeed, $6\theta_x=3\pi+2\pi/N$ and every promised weight $w$
is even, so their acceptance formula gives success $1/2+x^{3w}/2$.
For a direct construction, we implement a rotation in the plane of
zero-sum vectors, contracting towards a distribution whose first
coordinate is $1/2$. Compare the rotations in~\cite{shur} and the
uniform-centre embedding of Chen and Wu~\cite[Proposition~3.1]{cw}.
Use column distributions, put $\theta=2\pi/N$ and
take the basis $\nu=(1/2,1/4,1/4)^\top$, $u=e_1-\nu$, $v=e_2-e_3$.
Set $T\nu=0$, $Tu=u\cos\theta+v\sin\theta$ and
$Tv=-u\sin\theta+v\cos\theta$. The zero transition is the identity and
the one transition is $H=\nu\ind^\top+T/8$, where $\ind$ is the all-ones
vector. Columns sum to one. The $(u,v)$ coordinates of $e_i-\nu$
are $(1,0),(-1,1/2),(-1,-1/2)$. Each row of $[u\ v]$ has norm at most
$\sqrt{17/16}$. Thus every entry of $T$ has absolute value at most
$\sqrt{(5/4)(17/16)}<2$, ensuring positivity of $H$.

With $w$ ones and start $e_1$ the distribution is
$\nu+8^{-w}(u\cos w\theta+v\sin w\theta)$.
Accept precisely in state one. Its probability is
$1/2+8^{-w}\cos(2\pi w/N)/2$, giving the strict inequality on both
promised classes. This completes Theorem~\ref{th:agky}.

\subsection{The rate in a common order}\label{sec:common-rate}
Fix $N=2^d$ and $K\ge1$. For $\star\in\{\priv,\com,\perm\}$ let
$\varepsilon_\star(n)$ be the largest advantage over $1/2$ guaranteed
on every promised word of $\PM_n^k$ at width $K$. For a shared seed the maximum exists by
Section~\ref{sec:model}: worst-word success is continuous on a finite
simplex. For private coins the kernels range over a finite product of
compact simplices and there are finitely many orders.

\begin{proposition}\label{prop:common-rate}
Put $\gamma_n=2\varepsilon_{\com}(n)$. Then
$\gamma_{n+\ell}\le\gamma_n\gamma_\ell$ for all $n,\ell\ge1$.
For $K\ge2$,
\[
 \rho=\lim_{n\to\infty}\gamma_n^{1/n}
     =\inf_{n\ge1}\gamma_n^{1/n}\in[1/2,1],
 \qquad \rho<1\quad\text{if }K<N.
\]
For $K\ge2$ and $0\le c\le\rho$, success at least $1/2+c^n/2$ is possible
in a common order at every length. For $K\ge2$ and $c>\rho$ it is impossible at
every sufficiently large length.
\end{proposition}
\begin{proof}
Relabel the coordinates into the common reading order. Write $F(x)$ for
the required sign, $+1$ at residue zero and $-1$ at $N/2$. By finite
minimax there is a law $\nu_n$ on promised words such that
$|\E_{\nu_n} F(x)g(x)|\le\gamma_n$ for every width-$K$ table with
mean output sign $g$. Indeed, the payoff $F(x)g(x)$ is twice success
minus one, and negating the readout is allowed. A fair guess gives
$\gamma_n\ge0$.

Draw $x,z$ independently from $\nu_n,\nu_\ell$. Their concatenation
is promised and $F(xz)=F(x)F(z)$. Fix a deterministic table on $xz$.
Write $s(x)$ for the state at the cut and $g_s(z)$ for the continuation
from state $s$. By the suffix bound,
$\E_{\nu_\ell}F(z)g_s(z)=\gamma_\ell u_s$ with $|u_s|\le1$, also when
$\gamma_\ell=0$. Use $u_s$ as the mean sign of a prefix readout. Then
\[
 \E F(xz)g_{s(x)}(z)=\gamma_\ell\E F(x)u_{s(x)}
 \le\gamma_\ell\gamma_n.
\]
Averaging over the seed proves the first assertion.

For $K\ge2$ the template in Section~\ref{sec:point} gives
$\gamma_n\ge2^{-n}$ at every length. Since $\gamma_n\le1$, submultiplicativity gives
$\gamma_n\le\gamma_\ell^{\lfloor n/\ell\rfloor}$ for each $\ell$.
Taking $n$th roots and then the upper limit proves the infimum formula.
If $K<N$, \eqref{eq:finitewidth} gives $\gamma_n<1/3$ at some length.
The two claims about $c$ follow from the infimum and the limit,
respectively.
\end{proof}

\subsection{Width at a prescribed advantage}\label{sec:margin-width}
We now derive the width law in~\eqref{eq:target-scale}. First we bound
the best advantage at a specified width, writing the dependence on
$K$ implicitly as in Section~\ref{sec:common-rate}.

\begin{proposition}\label{prop:margin-width}
For $N=2^d\ge4$, $n\ge1$ and $3\le K\le 3N/4$,
\begin{equation}\label{eq:fixed-rate}
 \tfrac12 e^{-512n/(NK^2)}\le\varepsilon_{\priv}(n)
 \le\varepsilon_{\com}(n)\le\tfrac32 e^{-n/(4001NK^2)}.
\end{equation}
The upper bound holds also for $K=2$. For $0<\varepsilon\le1/6$
and $X$ as in~\eqref{eq:target-scale},
\[
 X/4000\le W_{\com}(n,N;\varepsilon)
 \le W_{\priv}(n,N;\varepsilon)\le16X.
\]
\end{proposition}

\begin{proof}
\textit{Upper bound on advantage.}
Take $2\le K\le3N/4$ and $M=N(4000K^2+4)$. By~\eqref{eq:finitewidth}
with $L=N$, success $2/3$ is impossible at length $M$, since
$K^2N/(N-K)\le4K^2$. Thus $\gamma_M<1/3$.
Proposition~\ref{prop:common-rate} gives
$\gamma_n\le 3^{-\lfloor n/M\rfloor}$. Use $\log3>1$ and
$M\le4001NK^2$ for the upper bound in~\eqref{eq:fixed-rate}.

\smallskip\noindent\textit{A private counter.}
For odd $q\ge3$ choose integers $h,a$ with $hq=aN+1$; then $h$ is odd.
Put $b=\pi/q$, $\delta=2b/N$ and
\[
 p=\tfrac12\left(1-\frac{\tan(b-\delta)}{\tan b}\right),
 \qquad \rho=\frac{\cos b}{\cos(b-\delta)}.
\]
Since $0<b-\delta<b\le\pi/3$, we have $0<p<1/2$ and $0<\rho<1$.
Factoring out $e^{ib}$ gives $1-p+pe^{2ib}=\rho e^{i\delta}$.
Start at zero modulo $q$. On a one add $a$ or $a+1$ with probabilities
$1-p,p$ respectively, independently; on a zero do nothing. Each one
multiplies the mean of $e^{2ibS}$ by $\rho e^{2\pi ih/N}$. Accepting
with probability $(1+\cos(2bS))/2$ therefore gives success
$1/2+\rho^w/2$ at promised weight $w$, since $\cos(2\pi hw/N)$ is
$1$ on the accepting class and $-1$ on the rejecting class.
Since $\cos(b-\delta)-\cos b\le b\delta$ and $\cos b\ge1/2$,
\[
 \rho^{-1}\le1+2b\delta\le\exp(4\pi^2/(Nq^2)).
\]
Taking the largest odd $q\le K$ for $K\ge3$, we have $q\ge K/2$.
Use $4\pi^2<128$ and $w\le n$ to obtain the lower bound
in~\eqref{eq:fixed-rate}.

\smallskip\noindent\textit{Inverting the bounds.}
Write $L=\log(1/\varepsilon)>1$ and $x=\sqrt{n/(NL)}$.
If $K=W_{\com}(n,N;\varepsilon)$ and $2\le K\le3N/4$, then
$2\varepsilon\le3^{-\lfloor n/M\rfloor}$ implies
$n<M(1+L)\le8002NK^2L$. Thus $X\le1+\sqrt{8002}\,K\le4000K$.
For $K=1$ we must have $n<N/2$; for $K>3N/4$ use $X\le N$.
Conversely, choose the least odd $q\ge\max\{3,16x\}$. The counter gives
advantage at least $e^{-L/2}/2=\sqrt\varepsilon/2\ge\varepsilon$.
Exact counting also works, so $W_{\priv}\le\min\{N,3+16x\}\le16X$.
A single seed suffices to implement a private program in the common
model.
\end{proof}

\subsection{The gain from changing the order}\label{sec:order-rate}
\begin{proposition}\label{prop:order-rate}
There are absolute constants $c,C>0$ such that for $N\ge8$,
$K=N/2+1$ and $n\ge1$,
\[
 \tfrac12 e^{-Cn/N^3}\le\varepsilon_{\priv}(n)
 \le\varepsilon_{\com}(n)\le C e^{-cn/N^3},\qquad
 \tfrac14 e^{-Cn/N^4}\le\varepsilon_{\perm}(n)\le C e^{-cn/N^4}.
\]
Thus for all sufficiently large $N$ the ratio
$\varepsilon_{\perm}(n)/\varepsilon_{\com}(n)$ is at least
$(4C)^{-1}\exp(cn/(2N^3))$. The lower bound for $\perm$ uses orders
with at most one descent, but the seed also selects the table.
\end{proposition}
\begin{proof}
The first bounds follow from~\eqref{eq:fixed-rate} since $N/2<K\le3N/4$.
For arbitrary orders, apply~\eqref{eq:fair-adv} with the largest
integer $j$ such that $n\ge8N^4+N^2+4jN^2$, using $1/2$ at shorter lengths.

For the lower bound set $q=N/2-1$, $r=N/2+1$, $h=q$, $a=N/4-1$
and $b=N/4$. These satisfy~\eqref{farey} even for $3\le q<17$.
Write $e(t)=\exp(2\pi i t)$. Relative to $e(h/N)$ the arguments of
$e(a/q)$ and $e(b/r)$ are $-x$ and $y$, where
$x=2\pi/(Nq)$ and $y=2\pi/(Nr)$. Put $D=\sin x+\sin y$,
$p=\sin x/D$ and $\lambda=\sin(x+y)/D$. Cancelling imaginary parts
after rotation gives
\[
 (1-p)e(a/q)+p e(b/r)=\lambda e(h/N).
\]
Since $x+y=2\pi/(qr)<1$,
\[
 0\le D-\sin(x+y)=\sin x(1-\cos y)+\sin y(1-\cos x)
 \le xy(x+y)/2\le xy\sin(x+y).
\]
Thus $1\ge\lambda\ge e^{-xy}$ with $xy=4\pi^2/(N^2qr)=O(N^{-4})$.

Select coordinates independently with probability $p$. Read the
selected set in increasing order, then its complement in increasing
order. As in Section~\ref{two}, start at zero and add $b$ modulo $r$
for each selected one. At the cut, even if the selected set is empty,
write $j$ for the current residue. Instead of rounding, put $z=e(j/r)$
and draw a residue $L$ modulo $q$ by
\[
 \Prb(L=\ell\mid j)=\frac{1+\Re(z\overline{u_\ell})}{q},
 \qquad u_\ell=e(\ell/q).
\]
The entries are nonnegative. Since $q\ge3$, both $\sum_\ell u_\ell$
and $\sum_\ell u_\ell^2$ vanish, so the entries sum to one and
$\E[u_L\mid j]=z/2$. Starting at $L$, add $a$ modulo $q$
for each remaining one. Give mean output sign $\Re u_s$ at final
residue $s$. Fold the draw into the first transition after the cut or,
if none, into the readout. The width is $r$.

For a word of weight $w$, the number $X$ of selected ones has law
$\mathrm{Bin}(w,p)$. The mean output sign is
\[
 \begin{aligned}
 \tfrac12\Re\E e\big(bX/r+a(w-X)/q\big)
 &=\tfrac12\Re\big[((1-p)e(a/q)+p e(b/r))^w\big]\\
 &=\tfrac12\lambda^w\cos(2\pi hw/N).
 \end{aligned}
\]
As $h$ is odd, the cosine is the required sign on the promise.
The advantage is $\lambda^w/4\ge\lambda^n/4$.
\end{proof}

\section{How long can one omit a state?}\label{sec:witnesses}
\subsection{Counters with one omitted residue}\label{sec:omitted}
Theorem~\ref{th:fixed} gives a constant-factor description of the two
fixed-order widths. To tell $N-1$ from $N$ we need a different construction.
At each level choose one residue that cannot be stored. Changing which
residue is missing makes it possible to count for longer.

Throughout this section $N=2^d\ge4$. Put $\sigma=N/2-1$. Then $\sigma$ is odd, $\sigma^2\equiv1\pmod N$ and
$\sigma N/2\equiv N/2\pmod N$. After bit $t+1$ label the $N-1$ states by all
residues except a prescribed $H_t$ modulo $N$. Start at zero with
initial omission $\sigma$. Add the bit to the represented value $z$. If the new
value would be $H_t$, move it by $+\sigma$ or $-\sigma$ with equal probability.
The output probability of one is $(1+\cos(2\pi \sigma z/N))/2$ at the final
level. All labels and omissions are fixed by the tables, with no
additional state. In particular the program never computes its own error.

For an integer schedule $H_0,\ldots,H_{L-1}$ and a word $w$ of length
$L$, write $W_i$ for its weight through bit $i$, numbering bits from one,
and put
\[
 F_H(w)=\{H_t-W_{t+1}:0\le t<L\}\subset\Z.
\]
Modulo $N$ this is the set of entrance residues requiring a first
correction somewhere in the block: until then $z$ is just the entrance
residue plus the running weight. If the integer set $F_H(w)$ has
diameter less than $\sigma$ then no trajectory needs
two corrections: a second would require two elements differing by
$\pm \sigma$ modulo $N$. Adding a constant to the whole schedule translates
the set.

\subsection{A shared schedule}
This is a translated-range problem from pursuit on a cycle. In the
terminology of~\cite[Propositions 3.2 and 4.1]{rabbit}, the word traces
a fixed hunter path and the schedule gives the rabbit positions.
An independent uniform initial translation converts range into capture
probability. Their construction already gives the order of this
expected range bound: lifting from the $L$-cycle into $[0,L)$ gives
at most two possible integer differences per modular difference. We
include a finite recursion to specify the constants.

\begin{lemma}[Shared schedule]\label{random}
For $L=4^j$ there is a finite random schedule with $0\le H_t\le8L$
such that for every fixed binary word
\[
 \E|F_H(w)|\le Lf_j,\qquad f_j=128/(128+j).
\]
\end{lemma}
\begin{proof}
Start at length one with the zero schedule. For $L=4l$ concatenate four
independent schedules of length $l$. Translate the first by a uniform
integer in $[0,6L]$, the second by $3L$ and the other two by zero. The
new entries are at most $6L+8l=8L$.

Before these translations the first two sets, including the offset for
bits already read, have pairwise cross-differences of magnitude at most
$8l+2l\le3L$. For each pair of elements exactly one of the $6L+1$
translations makes them equal. At a fixed translation each intersection
point arises from a unique pair. With $a=l f_{j-1}$ the expected size
of the union of all four sets is therefore at most
\[
 4a-\frac{a^2}{6L+1}
 \le L\left(f_{j-1}-\frac{f_{j-1}^2}{128}\right)\le L f_j.
\]
Indeed the first two sizes are independent, and $x+y-xy/(6L+1)$ is
increasing separately for $0\le x,y\le l$.
\end{proof}

Suppose $32L\le N$. Use a fresh shared schedule and an independent
uniform translation modulo $N$ in each block. Before reduction the
diameter is at most
$9L<\sigma$. Conditional on the entering value, the probability of any
correction is at most $Lf_j/N$. A fair sign may be chosen once per
block in the shared seed because there is at most one correction.
Multiplication by $\sigma$ turns a correction into $\pm1$ modulo $N$.
For every phase $x$, averaging the two signs changes $\cos x$ by at most
$1-\cos(2\pi/N)\le32/N^2$. For a fixed input, measure the phase after
each block as if the remaining bits were to be counted exactly.
Telescoping the expected changes bounds the final deviation of the
cosine from the correct sign by $32n f_j/N^3$ at $n=bL$. Thus
\begin{equation}\label{shared-low}
 6144 bL\le (128+j)N^3\quad\Longrightarrow\quad W_{\com}(bL,N)\le N-1.
\end{equation}
Indeed, the deviation is then at most $32\cdot128/6144=2/3$, so success
is at least $1-(2/3)/2=2/3$. Take the largest $j$ with $32\cdot4^j\le N$
and round $b$ down at the endpoint. This gives $T_{\com}(N)=\Omega(N^3\log N)$.

\subsection{Image loss in short blocks}\label{sec:image}
The diameter condition that prevents a second correction also limits the
number of distinct states a block can leave behind. This gives a converse
for the construction in~\eqref{shared-low}.

\begin{proposition}\label{prop:image}
Let $N=2^d\ge4$ and $1\le L<N$. Partition the common order in model
$\com$ into consecutive blocks of length $L$ and a possible remainder.
For each presampled table, label the $N-1$ states at every cut of every
complete block by distinct residues, depending only on the seed and level.
On bit $t+1$ of the block add the bit modulo $N$. If this gives the
omitted output label $H_t$, move instead to $H_t\pm\sigma$, where
$\sigma=N/2-1$. Require integer lifts of the schedule with
$\operatorname{diam} F_H(w)<\sigma$ for every block word $w$. The signs
and schedules may be arbitrarily correlated, and the readout is
unrestricted. Put
\[
 D=L\lceil(N-1)/L\rceil,\qquad
 r=\frac{L}{N(1+2\sum_{h=1}^{L-1}1/h)}.
\]
Success at least $2/3$ on each promised word requires
\[
 n<(D+L)\lceil2048N^2/r\rceil+N-1.
\]
\end{proposition}
\begin{proof}
Suppose there is room for $\lceil2048N^2/r\rceil$ independent tests of
length $D+L$ and a suffix of at least $N-1$ bits. In the common order,
start each test with $1^A0^{N-1-A}$ for $A$ uniform on $\{0,\ldots,N-1\}$
and pad with zeros to length $D$. The next $L$ bits form a complete
block $X$ for every seed. Independently of $A$, draw independent uniform
$Q,B$ in $[0,1)$. Put $W_0=0$ and
\[
 W_i=\lfloor iQ+B\rfloor,\qquad X_i=W_i-W_{i-1}\quad(1\le i\le L).
\]
These increments are binary. Use the first $N-1$ suffix bits to encode
another independent uniform residue in the same way as $A$, and fill
all spare positions with zeros. Fix a seed and work before conditioning
on the promise.

Subtract $W_i$ from the label after $i$ bits of $X$. At step $t+1$ only
$b_t=H_t-W_{t+1}\pmod N$ can move. Both destinations $b_t\pm\sigma$
lie outside $F=\{b_t:0\le t<L\}$ by the diameter condition. Each entrance
label in $F$ moves on its first encounter and then stays put; all other
labels are fixed. Thus the image of all entrance states under $X$ has
size at most $N-|F|$.

For $0\le t<t+h<L$, the fractional part of $(t+1)Q+B$ is uniform given
$Q$. Hence $W_{t+h+1}-W_{t+1}$ rounds $hQ$ up with probability equal to
its fractional part and down otherwise. Integrating over $hQ$ uniform on
$[0,h)$ gives mass $1/h$ at each interior integer and $1/(2h)$ at each
endpoint. These integers remain distinct modulo $N$, so
$\Pr(b_t=b_{t+h})\le1/h$. Thus the number $C$ of ordered pairs with equal
$b$-values, including the diagonal, satisfies
$\E C\le L+2\sum_{h=1}^{L-1}(L-h)/h$. Cauchy--Schwarz on the multiplicities
gives $|F|C\ge L^2$, so Jensen's inequality gives $\E|F|\ge L^2/(\E C)\ge Nr$.

Apply Lemma~\ref{lem:loss} to a whole test with $P=(I-R^{N/2})/2$.
Fix its entrance state $S$ with $Z=z$, put $u=\norm z_2^2$, and fix $X$.
Keep the exit projections $Z'$ from the full test law, without recomputing
them under this conditioning. As $A$ varies, at most $N-|F|$ exit states
occur. For $u>0$, Lemma~\ref{lem:sep} separates the $N$ rotations
$R^{A+W_L}z$ by at least $2u^{3/2}$. Each exit projection lies strictly
within $u^{3/2}$ of at most one rotation. Since $A$ is uniform,
\[
 \E[\norm{R^{A+W_L}Z-Z'}_2^2\mid S,X]\ge |F|u^3/N,
\]
also true for $u=0$. By independence of $X$ and $S$, \eqref{eq:loss} and
Jensen's inequality, $E-E'\ge r\E u^3\ge rE^3$. While $E'>0$,
$(E')^{-2}\ge E^{-2}(1-rE^2)^{-2}\ge E^{-2}+2r$. Since zero is absorbing,
after the tests $E\le1/(64N)$. By~\eqref{eq:last} the uniform suffix
bounds conditional success by $1/2+\sqrt{NE}/2\le9/16$. The promise has
probability $2/N$ for every seed, so the same bound holds after averaging.
\end{proof}

For $N\ge32$ take the largest $L=4^j$ with $32L\le N$. Then $N<128L$,
so $r^{-1}=O(\log N)$ and $D+L<3N$. The translated schedules
in~\eqref{shared-low} satisfy $\operatorname{diam} F_H(w)\le9L<\sigma$
for every word. Thus Proposition~\ref{prop:image} matches the order
$N^3\log N$ within this class. Without the jump restriction, if the old
omission is $a$ and the bit is $x$, ordinary addition leaves
$a+x$ vacant. Sending any required correction to this vacancy makes the
transition a bijection between the two sets of $N-1$ labels. The image
argument gives no such bound for unrestricted common-order programs.

\subsection{A deterministic schedule}
For private coins the schedule itself must not require a persistent random
seed. We need a single list that works for all words, rather than a bound
in expectation for each word. A single ramp of digit coefficients occurs
in the construction of Besicovitch sets in~\cite[Section~3.1]{cyz}.
Here the ramps repeat to control paths with variable slope.

\begin{lemma}[Deterministic schedule]\label{det}
Let $L=2^\ell$ and $3m^3\le\ell$ with $m\ge1$. There is an integer schedule
$0\le H_t<L$ such that $|F_H(w)|\le7L/m$ simultaneously for every word
of length $L$.
\end{lemma}
\begin{proof}
Write $t=L\sum_{i=1}^\ell e_i(t)2^{-i}$ with $e_i(t)\in\{0,1\}$. Take
$m^2$ consecutive cycles of $3m$ coefficients $q_i$ each. A cycle
starts with $0,1/m,\ldots,1$ and fills its remaining positions with ones.
Use zero for any unused final positions. Define
\[
 G_t=L\sum_{i=1}^\ell q_i e_i(t)2^{-i},\qquad H_t=\lfloor G_t\rfloor.
\]
Fix the word only now. Let $f(t)=W_{t+1}$ at the integers $0\le t<L$;
extend linearly between them and constantly on the last unit interval.
All slopes lie in $[0,1]$. Let $P_i$ be the average slopes on the
level-$i$ dyadic intervals of $[0,L]$.
For $a<b$, integration of each cell average gives
$\int(P_b-P_a)^2=\int P_b^2-\int P_a^2$. These differences sum to at
most $L$ over the cycles. Thus some cycle $a+1,\ldots,b=a+3m$ satisfies
$\int(P_b-P_a)^2\le L/m^2$.

For each level-$a$ interval $I$ let $p$ be its slope average and choose
$i\in\{a+1,\ldots,a+m+1\}$ with $|q_i-p|\le1/m$. Partition $I$ into
level-$(i-1)$ cells $J$, half-open on the right. On $J$ the first $i-1$
digits are fixed. Since $|q_{i+s}-p|\le(1+s)/m$ through level $b$,
\[
 \operatorname{osc}_J(G_t-pt)
 \le |J|\left(\sum_{s\ge0}\frac{1+s}{m2^{s+1}}+2^{-(b-i+1)}\right)
 \le 3|J|/m
\]
on its integer points. Interpolation at level-$b$ endpoints approximates
$f$ within $L2^{-b}$. Consequently
\[
 \operatorname{osc}_J(f(t)-pt)\le \int_J |P_b-P_a|+2L2^{-b}
 \le\int_J |P_b-P_a|+|J|/m,
\]
as $b-i+1\ge2m$. The number of distinct integer values of
$\lfloor G_t-f(t)\rfloor$ in $J$ is at most the sum of these two
oscillations plus two. The rounding allowance is at most $|J|/m$ since
$|J|\ge2^{2m}$. Summing over the partition and applying Cauchy--Schwarz
gives at most $6L/m$, as required.
\end{proof}

\subsection{The cost of corrections}
The distribution of the entering residue can be highly nonuniform. A
small set of possible correction sites does not by itself bound its
probability. The following calculation handles every deterministic
sequence of sites.

Fix the entire word. In the frame of the true running weight $w$ let
$p$ be the law on $\Z_N$ of the error $\sigma(z-w)$. An update empties one
site $i=\sigma(H_t-w)$, using the weight through the current bit, and splits
its mass $x=p_i$ equally between its two neighbours. This local update
also occurs in the meteor process~\cite[Section~2]{meteor}. Here the
schedule is deterministic and depends, in error coordinates, on the
input. Set $g(j)=j(N-j)$ on representatives $0\le j<N$ and
\[
 \Phi(p)=\sum_{u,v}p_u p_v g(u-v),\qquad 0\le\Phi(p)\le N^2/4.
\]
The centred second difference obeys
$[g(j+1)+g(j-1)]/2-g(j)=N\ind_{j=0}-1$ on the cycle. Replacing the
first factor of $p\otimes p$ by the new law $p'$ changes the potential
by $x(Np_i-1)$. Replacing the second changes it by $x(Np'_i-1)=-x$.
Thus
\begin{equation}\label{potential}
 \Phi(p')-\Phi(p)=Nx^2-2x.
\end{equation}
Start at zero and let $J$ be the sum of the masses moved, equivalently
the expected number of corrections. If at most $M$ updates move positive
mass then telescoping and Cauchy--Schwarz give
\[
 J^2\le M\left(N/4+2J/N\right).
\]
For $N\ge64$ take $L=N/8$, $\ell=\log_2 L$, $m=\lfloor(\ell/3)^{1/3}\rfloor$
and repeat the deterministic schedule of Lemma~\ref{det}. In any block
the sites are nonadjacent, since the unscaled differences have magnitude
at most $2L<\sigma$ and $\sigma^2\equiv1\pmod N$. Once a site is emptied it cannot
be refilled in that block. Thus $M\le7n/m$ for complete blocks.
At $n=mN^3/4096$ there are $mN^2/512$ complete blocks. For $y=J/N^2$,
\[
 y^2\le(7/4096)(1/4+2y),\qquad y<1/32.
\]
The last inequality follows by evaluating the quadratic at $1/32$ and
using monotonicity above that point. Let $S$ be the integer sum of the
signed unit steps in the error frame. The cross terms in $\E S^2$ vanish
by conditional symmetry of each fresh sign, so $\E S^2=J$. Success on
every promised word is
\[
 \E\cos^2(\pi S/N)\ge1-\pi^2J/N^2>11/16>2/3.
\]
Since $m=\Theta(d^{1/3})$, this proves the private lower bound and
completes Theorem~\ref{main}.

\section{Random bits for the order}\label{sec:accuracy}
For PartialMOD modulo $N=2^d$, how much randomness is needed when the
error must go to zero? Recall $\alpha_*$ from~\eqref{same}. We now vary
the order budget instead of imposing the cap in model $\one$.
Let $R_{\rm ord}$ be the minimum number of independent fair bits needed
to select an order at width below $N$ and worst-input error at most
$\varepsilon$. Extra randomness is unrestricted provided it cannot
change the selected order. We allow all orders in the minimum and do not
charge for storage of the list from which the order is selected.

\begin{samepage}
\begin{proposition}[Order randomness]\label{prop:accuracy}
Put $Q=d+1$. Let $s=s(N)\ge2$ be an integer with
$s=o(\sqrt N/Q^{3/4})$ and put $\varepsilon=2^{-s}$. Let $n_s$ be the
least power of two at least
\begin{equation}\label{eq:accuracy}
 (2N-1)\left(\left\lceil\frac{N^2}{8\alpha_*}\right\rceil+
             \left\lceil\frac{sN^2}{4\alpha_*}\right\rceil\right)+N-1.
\end{equation}
For all sufficiently large $N$, at $n=n_s=\Theta(N^3Q^{3/2}s)$ every
common-order program of width below $N$ has worst-input success at most
$1/2+e^{-2s}/2$. The order budget satisfies
\begin{equation}\label{eq:bits}
 s-2\le R_{\rm ord}\le s+\lceil\log_2(16n)\rceil.
\end{equation}
The upper bound uses one deterministic table and readout, orders with
at most one descent, and width $O(N^{2/3}\sqrt Q\,s^{2/3})=o(N)$.
The lower bound applies even to the min-entropy of any admissible order
distribution.
\end{proposition}
\end{samepage}
\begin{proof}
Use the common-order law of Section~\ref{sec:correlated} with
$j=\lceil sN^2/(4\alpha_*)\rceil$ in~\eqref{decay}. The energy before
the uniform suffix is at most $e^{-4s}/N$, so~\eqref{eq:last} gives
the asserted advantage bound.

For the upper bound take the least odd
$q\ge\max\{17,(32n(s+2)\log 2/N)^{1/3}\}$. The condition on $s$ gives
$q=O(N^{2/3}\sqrt Q\,s^{2/3})=o(N)$, so $2q\le N$ eventually. Since
$r\ge q$, the uniform subset in Proposition~\ref{prop:seeds} gives
error at most $2\exp(-Nq^2r/(32n))\le\varepsilon/2$ on each promised
word.

Use the multiplicative version of Newman's sampling argument~\cite{newman}
as in Lalonde, Mande and de Wolf~\cite[Theorem~1.6 and Section~3]{lmw}.
Only the number of tests and the error on each test matter here. Draw
$J=2^{s+\lceil\log_2(16n)\rceil}$ such orders independently. For a fixed
promised word let $Y$ count failures. Then
$\E 2^Y\le(1+\varepsilon/2)^J\le\exp(J\varepsilon/2)$. By Markov's
inequality and a union bound, the probability that some promised word
has more than $J\varepsilon$ failures is at most
\[
 2^n\exp[-J\varepsilon(\log 2-1/2)]<1,
\]
since $J\varepsilon\ge16n$. Fix a successful list, allowing repetitions,
and choose its index uniformly. The list is nonuniform; this argument
does not provide an efficient generator.

Conversely, let $p$ be the largest point mass of the selected order
$\Pi$. Conditioning on a most likely order gives a common-order program,
even when the remaining coins and the table depend on the order. Some promised word
therefore has conditional error at least $(1-e^{-2s})/2$. Its original
error is at least $p(1-e^{-2s})/2$, so $p\le4\varepsilon$. This proves
$H_\infty(\Pi)=-\log_2 p\ge s-2$. A selector using $R$ fair bits has
$p\ge2^{-R}$, proving~\eqref{eq:bits}.
\end{proof}

For the integer budget one can sharpen both additive constants. Since
$s\ge2$, the largest atom is strictly below $4\varepsilon$, whence
$R_{\rm ord}\ge s-1$. For $n=2^m$ the same calculation with
$J=4n/\varepsilon$ gives exponent $n(2-3\log 2)<0$. Thus
$R_{\rm ord}\le s+m+2$. This does not change the table or the width.

If $s\to\infty$ the achieved success tends to one and the common-order
bound below width $N$ tends to $1/2$. If $s/\log N\to\infty$, then
$R_{\rm ord}=(1+o(1))s$ since $\log n=O(\log N)$ in this range. For
example, $s=\lceil N^{1/4}/Q^{3/4}\rceil$ gives
$n_s=\Theta(N^{13/4}Q^{3/4})$ and width $O(N^{5/6})$ with one descent.
At the same error requirement the common-order width is $N$, giving
a ratio $\Omega(N^{1/6})$.

\subsection{Generating the order without a stored list}
The list in Proposition~\ref{prop:accuracy} saves random bits but can be
large. We give two ways to compute an order directly from a seed. The
first uses polynomial evaluation. The second saves bits for growing $s$
by combining groups of positions at several scales.

\begin{proposition}[Explicit order selectors]\label{prop:explicit}
Let $N=2^d$, $Q=d+1$ and let $s=s(N)\ge2$ be an integer with
$s=o(\sqrt N/Q^{3/4})$. Take $n=n_s=2^m$ from Proposition~\ref{prop:accuracy}.
Put $L=(s+2)\log 2$ and supply the least odd $q\ge\max\{17,(32nL/N)^{1/3}\}$.
Write $r=q+(N\bmod q)$, $p=r/N$ and $t=np$.
For all sufficiently large $d$, given $d,s,q$ and a seed, two uniform
algorithms generate orders in time polynomial in $n,s$, using respectively
\[
 (2s\log 2+O(1))m\qquad\text{and}\qquad O(m+s\log(m+1))
\]
independent fair bits. Each order lists a $t$-set and then its complement,
both in increasing order, so there is at most one descent. Each position
belongs to the first part with probability exactly $p$. With either
selector the single
deterministic table and readout of Section~\ref{two} use at most
$r<2q=o(N)$ states and have error at most $2^{-s}$ on each promised word.
\end{proposition}

These are budgets for higher accuracy, not the $m+d$ allowance in
model $\one$. Neither construction gives the general $s+O(m)$ bound
of the list argument. We prove the first bound here and the second in
Section~\ref{sec:multi}.

\begin{proof}[Proof of the first bound]
Number positions from $0$ to $n-1$. Both algorithms first generate a set
$T$ of variable size. To obtain a $t$-set, remove excess positions or
add missing ones, in increasing index order. Then translate the repaired
set by bitwise addition modulo two with an independent uniform $m$-bit
vector. This gives the asserted marginals for any law of $T$.

Fix the translation and apply its inverse to the positions of the ones
in a fixed word, obtaining a set $W$ of size $w$. Write
$\Delta(U)=|T\cap U|-p|U|$ for any set of positions $U$. The count $X$
of ones read before the cut satisfies
\[
 X-pw\ \text{lies between}\ \Delta(W)\ \text{and}\ -\Delta(W^c).
\]
Indeed $|T|-t=\Delta(W)+\Delta(W^c)$, and the repair changes the count
of ones in the same direction as the size, by at most as much. The phase
deviation in~\eqref{eq:phase} is $(X-pw)/(qr)$ before rounding. Rounding
costs at most $1/(2q)$ turns and a wrong answer on the promise requires
a deviation of at least $1/4$ turn. Hence an error requires
\begin{equation}\label{eq:repair}
 \max\{|\Delta(W)|,|\Delta(W^c)|\}\ge |X-pw|\ge u,
 \qquad u=\frac{r(q-2)}4\ge(1-2/q)\sqrt{2tL}.
\end{equation}
The last bound uses $r\ge q$ and $Nq^3\ge32nL$.

Choose an integer $\ell$ with $|\ell-L|\le0.51$. Identify the positions
with $\F_{2^m}$ in a binary basis. Take a polynomial $P$ of degree
$<2\ell$ with independent uniform coefficients and let $T$ consist of
positions $x$ where the integer representing $P(x)$ is below $t$.
Any $j\le2\ell$ distinct evaluations are independent and uniform by the
Vandermonde matrix on the first $j$ coefficients. Thus the corresponding
membership indicators are independent with mean $t/n=p$. This holds for
$T$; we need no such independence after repair.

For each fixed $U$, expand $\Delta(U)^{2\ell}$ and partition the labelled
factors by equal positions. Singletons vanish. A centred indicator has
absolute moments of orders at least two bounded by its variance, at most
$p$. For $j$ blocks the sum over distinct positions thus costs at most
$(np)^j=t^j$. Counting partitions by block sizes gives
\begin{equation}\label{eq:selector-moment}
\begin{aligned}
 \E\Delta(U)^{2\ell}
 &\le (2\ell)!\sum_{j=1}^{\ell}\frac{t^j}{j!}[z^{2\ell}](e^z-1-z)^j\\
 &\le (2\ell-1)!!\,t^\ell
     \sum_{a=0}^{\ell-1}\frac{(2\ell^3/t)^a}{(2a)!}.
\end{aligned}
\end{equation}
Indeed $e^z-1-z$ is bounded coefficientwise by $z^2e^z/2$. With
$j=\ell-a$, division by $(2\ell-1)!!\,t^\ell$ then leaves at most
$2^a(\ell!/j!)j^{2a}/(t^a(2a)!)$. The last sum is at most
$\exp(\ell^3/t)$ since $(2a)!\ge2^a a!$.

We use $(2\ell-1)!!\le\sqrt2(2\ell/e)^\ell$: the ratio of the left
side to $(2\ell/e)^\ell$ increases to $\sqrt2$ by Stirling's formula
and $\log(j+1/2)\ge\int_j^{j+1}\log x\,dx$. Applying Markov's inequality
to both sets in~\eqref{eq:repair} bounds the error by
\[
 2\sqrt2\,e^{-L}\exp\left(0.51^2/L-2\ell\log(1-2/q)+\ell^3/t\right),
\]
since $\ell\log(\ell/L)-\ell+L\le(\ell-L)^2/L$. Here
$q=\Theta(N^{2/3}\sqrt Q\,s^{2/3})$ and $t=\Theta(N^{8/3}Q^2s^{5/3})$,
so $s/q$ and $s^3/t$ tend to zero. As $L\ge4\log 2$ and
$2\sqrt2\exp(0.51^2/(4\log 2))<4$, the bound is eventually below
$4e^{-L}=2^{-s}$, even for bounded $s$.

The coefficients and translation use $(2\ell+1)m$ bits. For the field,
enumerate the $n$ monic binary polynomials of degree $m$, stopping at
one coprime to every $X^{2^i}-X$ for $1\le i\le m/2$. This tests for
irreducibility: a factor of degree $i$ that is irreducible divides
$X^{2^i}-X$, whose roots have degree at most $i$. A polynomial passing
the test exists since the proper subfields of $\F_{2^m}$ together have
at most $\sum_{i=1}^{\lfloor m/2\rfloor}2^i<2^m$ elements. Modular squaring
and polynomial gcds give polynomial time in $m$ per candidate. Evaluation,
repair and listing take polynomial time in $n,s$.
\end{proof}

Choosing $\ell$ needs no real arithmetic. Put
$J=m+\lfloor\log_2(s+2)\rfloor+2$ and take
\[
 L'=(s+2)\left(2\sum_{i=0}^{J-1}\frac{3^{-(2i+1)}}{2i+1}+9^{-J}\right).
\]
The omitted tail of the series for $2\operatorname{arctanh}(1/3)=\log 2$
is positive and at most $3\cdot9^{-J}/4$ by geometric summation. Thus
$0<L'-L<(s+2)9^{-J}<0.01$, so rounding $L'$ to the nearest integer gives
a suitable $\ell$. If $q$ is not supplied, using $L'$ in the threshold
increases its cube by less than $32(n/N)(s+2)9^{-J}<1$. The resulting
odd integer is $q$ or $q+2$. Both proofs still apply with this integer
used throughout, including in the table and cut. All parameter computations use
polynomial bit length: the two ceilings in~\eqref{eq:accuracy} can be
evaluated by squaring and integer comparisons. Thus $d,s$ suffice if the
computed modulus is used throughout.

\section{Further questions and verification}\label{sec:verification}
The fixed-order comparison is sharp up to constants for PartialMOD.
At the same length $N^3$, must every order-only program use
$\Omega(N^{2/3})$ states? Even a lower bound for a single fixed table
with arbitrary distributions on one-descent orders would help identify
what is lost in the phase construction. For total divisibility the
additional logarithms come from choosing among many scales. It is not
known here whether those factors are necessary.

For common orders the remaining factor $\sqrt{\log N}$ between the
bounds on $T_{\com}$ has a different origin. The checkpoint proof
protects against any missing rotation that is a function of the
revealed crossing variables. The image estimate of
Proposition~\ref{prop:image} exploits actual state collisions but fails
when repairs fill vacant labels. A sharper test might use restrictions
on the missing rotations imposed by the intervening transitions.
Finally, can a polynomial-time order generator achieve the
$s+O(\log n)$ random bits of the nonuniform list in
Proposition~\ref{prop:accuracy} throughout its range?

\subsection*{Scope of the Lean proofs}
The supplement gives Lean~4 proofs for specified statements on actual
programs. In particular the dyadic comparison for divisibility uses
$D=2^j$, $j\ge43$, $m=D^8$ and $n=m^3$. For one fixed table at
$\lceil\log_2 n\rceil+6$ selector bits it proves an upper bound
$C D^7$, where $C=4+4096(2\cdot1024!\cdot1025+1)$. Both minima are
attained and the common-order width exceeds $m/2200$. The constant is
large; a strict saving is not asserted at $j=43$. Before list compression, the
sample is Bernoulli. The split between sorted runs can vary, but the
machine changes phase at a fixed level. The proof bounds a shifted
binomial count modulo 1024 instead of using Lemma~\ref{lem:sorted}.

The table lists selected entry points. The namespace for the last
three rows is \texttt{Saturation}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Dyadic divisibility & \texttt{FrontTotal.comparison}\\
Unbounded width ratio & \texttt{FrontTotal.unbounded}\\
Both AGKY conventions & \texttt{Margin.AGKY.answer}\\
Uniform width & \texttt{Margin.uniform\_width}\\
Common-order rate & \texttt{Margin.common\_rate\_threshold}\\
Random-order counter & \texttt{Margin.free\_counter}\\
PartialMOD at $N^3$ & \texttt{Comparison.one\_descent\_cubic}\\
Quartic thresholds & \texttt{Comparison.quartic\_chain}\\
High accuracy & \texttt{Accuracy.order\_comparison}\\
\bottomrule
\end{tabular}
\end{center}

For Theorem~\ref{th:agky}, \texttt{Margin.AGKY.works\_iff} identifies
the matrix model with private coins at positive advantage, and
\texttt{Margin.AGKY.answer} gives both exact minima. The uniform width
bound in Proposition~\ref{prop:margin-width} is formalised with the
printed constants by a different lower-bound argument: the proof
packs rotations of conditional distributions. Proposition~\ref{prop:common-rate}
is checked for the common-order model, including equality at the
critical base. For Proposition~\ref{prop:order-rate} the formal bounds
include~\eqref{eq:fair-adv}, the private odd counter and a free-order
advantage of at least $\exp(-2048n/N^4)/4$. The common upper bound
in~\eqref{eq:fixed-rate} from the signed test and the comparison of the
two rates are deductions in the text.

For PartialMOD the formal cubic comparison assumes $N\ge64$, uses
$4d$ bits and gives common width above $N/2200$ and order-only width
whose cube is at most $131072N^2$. The formal all-length comparison
uses factor 15051 rather than 311. The proof for the common-order
threshold uses a finite grid, a different bias function and a larger
constant. Under \texttt{Accuracy.regime}, the formal high-accuracy proof
rounds $s$ times \texttt{Ratio.nStar} up to a power of two, not necessarily
the length in~\eqref{eq:accuracy}. Its selector is a list. The private
omission witness also uses a different schedule with the same log
exponent. The supplement records the exact declarations. The signed test and improved constants, the stronger
total bounds, the all-length repair, Proposition~\ref{prop:image}
and the efficient selectors are proved in the text, not by these Lean
statements.

\appendix
\section{An order selector at several scales}\label{sec:multi}

We prove the second bound in Proposition~\ref{prop:explicit}. To save
random bits, we first give each group of positions a single label. We
then combine several groups into one parent, using a short random seed
to specify how each possible parent label determines the labels of all
its children. For a fixed test set, we track its discrepancy as a sum
of functions of single labels. A few blocks may give functions that
are too large. We bound their entire contribution before proceeding
to the next scale.

\subsection{The bit source}
A string $x$ of $D$ random bits has bias at most $2^{-\rho}$ if every
parity sign $(-1)^{\sum_{j\in J}x_j}$ with $J$ nonempty has expectation
of absolute value at most $2^{-\rho}$. We use the polynomial evaluation
method of Alon, Goldreich, H\aa stad and Peralta~\cite{aghp}. For an integer
$\rho\ge1$, let $z$ be the least power of two at least
$\rho+\lceil\log_2 D\rceil$. Use $2z$ fair bits to choose independent
uniform $\alpha,\beta\in\F_{2^z}$ and output
\[
 \lambda(\alpha\beta^j),\qquad 0\le j<D,
\]
where $\lambda$ is any fixed nonzero binary linear functional.
Conditional on $\beta$, a nonempty parity is uniform unless $\beta$
is a root of a specified nonzero binary polynomial of degree below $D$.
The exceptional probability is at most $(D-1)2^{-z}\le2^{-\rho}$.

To construct the field in time polynomial in $z$, start with $c=1$
in $\F_2$. Maintain an element $c$ of absolute trace one. Adjoin a
root $\eta$ of $X^2+X+c$, irreducible since $x^2+x$ always has absolute
trace zero. The conjugates $\eta,\eta+1$ sum to one, so $c\eta$ has
relative trace $c$ and absolute trace one. This doubles the binary
dimension at each step and supplies a basis in which we may take
$\lambda$ to be the first coordinate. Reduction by $\eta^2=\eta+c$ needs
at most five multiplications in the preceding field per multiplication,
so $O(z^3)$ bit operations suffice per product.

Write $\E_*$ for expectation with independent uniform bits. For any
real function $f$ of the bits, let $\mathcal A(f)$ be the sum of the
absolute values of its coefficients in the basis of parity signs,
including the constant. The signs form an orthonormal basis under
$\E_*$, and their products are signs of parities. Thus $\mathcal A$
is subadditive and submultiplicative, and under the stated bias bound
\begin{equation}\label{eq:selector-bias}
 |\E f-\E_* f|\le2^{-\rho}\mathcal A(f).
\end{equation}
If $f$ depends on only one label encoded by $\log_2 B$ bits and
$|f|\le A$, then $\mathcal A(f)\le BA$: at most $B$ coefficients can
be nonzero, each of magnitude at most $A$.

\subsection{How to generate the labels}
Use $n,N,s,L,q,r,p,t,u$ as in Proposition~\ref{prop:explicit} and
\eqref{eq:repair}. Put
\[
 g=2^{\lfloor\log_2(N/r)\rfloor},\qquad M_0=n/g,\qquad
 S=2^{\lceil\log_2 s\rceil},\qquad \nu_0=\log_2(M_0/S).
\]
Here $t\le M_0<2t$. We may assume $\nu_0>2048$ and $d\le\nu_0$,
since $t/S=\Omega(N^{8/3}Q^2s^{2/3})$. Partition the positions into
$M_0$ consecutive groups of size $g$. Write $[B]=\{0,\ldots,B-1\}$.
Initially $B=N$. A label in $[B]$ selects at most one position in its
group: divide the first $gr$ labels into $g$ successive intervals of
size $r$, one for each position, and let all other labels select none.
A uniform label would select each position with probability $p$. The
generator need not give uniform labels.

At scale $\nu$ there are $M=S2^\nu$ groups with label alphabet $[B]$,
where $B\le2^\nu$. Start at $\nu=\nu_0$. While $\nu>2048$, put
\[
 H=2^{\lfloor\nu/8\rfloor},\qquad \nu'=\nu-\lfloor\nu/8\rfloor,
 \qquad M'=M/H,\qquad B'=2^{\nu'},\qquad
 \kappa=\lceil16S/\nu\rceil.
\]
Combine each consecutive block $I_j$ of $H$ children into one parent
$j$. For every child $i$ and potential parent label $v\in[B']$, form
an entry $\xi_{i,v}\in[B]$. Use successive groups of $\log_2 B$ bits
in a single string with
\[
 D=MB'\log_2 B,\qquad \rho=700\nu\kappa,
\]
filling the array in lexicographic order. If parent $j$ receives label
$v$, each $i\in I_j$ receives $\xi_{i,v}$. Continue with $\nu',M',B'$.

At the terminal scale $1792\le\nu\le2048$, generate the $M$ labels
directly with $D=M\log_2 B$ and $\rho=10\nu s$. All strings use
independent seeds. Trace labels back through the arrays to obtain the
original groups' labels. Their selections form $T$. Repair to size $t$,
translate and list the two parts as in the first construction. The
generator uses neither the input word nor any of the tests below.

\subsection{Following one discrepancy}
Fix the final translation and a set of positions $U$. For each initial
group $i$, let $y_i(v)$ count its selections in $U$ at label $v$,
minus $p$ times the number of positions of $U$ in the group. Thus
$\Delta(U)$ is the sum of these values at the actual labels. Under a
uniform label the count is Bernoulli, so $y_i$ has mean zero, absolute
value at most one and variance at most $1/4$.

We expose the arrays in order of decreasing $\nu$. Write $\E_v$ for
the uniform average over a label alphabet. At each scale we maintain
\begin{equation}\label{eq:selector-invariant}
 \E_v y_i(v)=0,\qquad |y_i(v)|\le A_\nu,\qquad
 \frac1H\sum_{i\in I}\E_v y_i(v)^2\le V_\nu,
\end{equation}
for every group $i$ and every block $I$ in the partition into consecutive
blocks of length $H=2^{\lfloor\nu/8\rfloor}$, even at the terminal scale.
Here
\[
 A_\nu=2^{\nu/32},\qquad V_{\nu_0}=1/4,\qquad
 V_{\nu'}=V_\nu+\delta_\nu,\qquad \delta_\nu=2^{-\nu/64}.
\]
In particular $V_\nu\le0.26$, since summing $\delta_\nu$ over all
integers $\nu>2048$ gives $2^{-32}/(2^{1/64}-1)<2^{-24}$.

Given one array, define
\[
 Y_j(v)=H^{-1/2}\sum_{i\in I_j}y_i(\xi_{i,v}),\qquad
 \mu_j=\frac1{B'}\sum_{v\in[B']}Y_j(v).
\]
Partition the parents into consecutive blocks $J$ of length
$H'=2^{\lfloor\nu'/8\rfloor}$ and put $F=H'B'$. Call $J$ defective if
\[
 \max_{j\in J,v}|Y_j(v)|>A_{\nu'}/2
 \qquad\text{or}\qquad
 \frac1F\sum_{j\in J,v}Y_j(v)^2>V_\nu+\delta_\nu.
\]
Define $y'_j(v)=Y_j(v)-\mu_j$ except on defective blocks, where we
set $y'_j$ identically zero. This restores~\eqref{eq:selector-invariant}
at scale $\nu'$: centring at most doubles the maximum absolute value
and cannot increase the average square. We discard blocks only in the
analysis, not when generating labels.

Call the stage successful if fewer than $\kappa$ blocks are defective
and $|\sum_j\mu_j|\le\delta_\nu\sqrt{SM'}$. Then for \emph{every}
assignment of parent labels $v_j$,
\begin{equation}\label{eq:selector-step}
 \left|\frac{\sum_j\sum_{i\in I_j}y_i(\xi_{i,v_j})}{\sqrt M}
 -\frac{\sum_j y'_j(v_j)}{\sqrt{M'}}\right|\le 2\delta_\nu\sqrt S.
\end{equation}
Indeed the first quotient is $\sum_jY_j(v_j)/\sqrt{M'}$. Subtracting
all means costs at most $\delta_\nu\sqrt S$. Each discarded centred
value is bounded by $2\sqrt H A_\nu$. Since $\kappa\le S/2$ ($S$ is
even) and $\nu'\ge7\nu/8$, the remaining cost divided by $\sqrt S$
is at most
\[
 \frac{2\kappa H'\sqrt H A_\nu}{\sqrt{SM'}}
 \le 2^{1-3\nu'/8+3\nu/32}\le2^{1-15\nu/64}\le\delta_\nu.
\]

\subsection{Bounding the number of defective blocks}
Condition on all earlier arrays. For the present array, first suppose
the bits are independent and uniform, using $\E_*$ for this ideal law.
The variables $Y_j(v)$ are then independent over pairs $(j,v)$ because
they use disjoint entries. Each is a sum of independent centred terms
bounded in absolute value by $A_\nu/\sqrt H\le 2^{1/2-\nu/32}\le1$,
with total variance
\[
 \lambda_j=\E_* Y_j(v)^2=\frac1H\sum_{i\in I_j}\E_{c\in[B]} y_i(c)^2\le V_\nu.
\]
For any such sum $Z$ with total variance $\sigma^2$, we have
\begin{equation}\label{eq:selector-aux}
 \E_* e^{\pm Z}\le e^{\sigma^2},\qquad
 \E_* |Z|^{2\ell}\le 2e^{\sigma^2}(2\ell)!\qquad(\ell\ge1).
\end{equation}
Indeed for one summand $X$ the exponential series gives
$\E_* e^{\pm X}\le 1+(e-2)\E_* X^2\le e^{\E_* X^2}$. Multiply, then
retain the term of degree $2\ell$ in $e^Z+e^{-Z}$.

To transfer the estimate to the actual array we majorise the indicator
of a defective block $J$ by the nonnegative function
\[
 U_J=\sum_{j\in J,v}\left(\frac{2Y_j(v)}{A_{\nu'}}\right)^{256}
 +\left(\frac{\sum_{j\in J,v}(Y_j(v)^2-\lambda_j)}{F\delta_\nu}\right)^{16}.
\]
The first term covers the maximum and the second covers the average
square since $\lambda_j\le V_\nu$. We claim
\begin{equation}\label{eq:selector-witness}
 \E_* U_J\le 2^{-4\nu},\qquad \mathcal A(U_J)\le2^{600\nu}.
\end{equation}
For the first term, use~\eqref{eq:selector-aux},
$2e^2(256)!\le2^{2053}$ and $F\le2^{9\nu'/8}$. Its expectation is at
most $2^{2309-55\nu'/8}$. For the second, each centred variable
$Y_j(v)^2-\lambda_j$ has absolute moment of order $16$ at most
$2^{15}(2e^2(32)!+1)\le2^{190}$. In expanding the sixteenth power
of the sum, any index pair occurring only once gives zero expectation.
At most eight distinct pairs remain. There are at most $16^{16}F^8$
terms, by specifying a partition of the sixteen slots and assigning
pairs to its blocks. H\"older's inequality bounds each expectation in
absolute value by $2^{190}$. Dividing by $(F\delta_\nu)^{16}$ and using
$F\ge2^{\nu'}$ gives at most $2^{254-8\nu'+\nu/4}$. Both exponents are
below $-4\nu-1$ since $\nu>2048$ and $\nu'\ge7\nu/8$.

For the norm, each child function has norm at most $BA_\nu$, so
$\mathcal A(Y_j(v))\le\sqrt H BA_\nu\le2^{2\nu}$. Consequently
\[
 \mathcal A(U_J)\le F(2^{1+2\nu})^{256}
     +\left(2^{\nu/64}(2^{4\nu}+1)\right)^{16}\le2^{600\nu},
\]
proving~\eqref{eq:selector-witness}. For any $\kappa$ distinct blocks,
apply~\eqref{eq:selector-bias} to the product of their functions $U_J$.
They are independent under the ideal law. Thus the actual probability
that all these blocks are defective is at most
\[
 2^{-4\nu\kappa}+2^{-700\nu\kappa}2^{600\nu\kappa}.
\]
There are at most $(eS2^\nu/\kappa)^\kappa\le2^{2\nu\kappa}$ choices
by the binomial bound and $S/\kappa\le\nu/16$. The probability of at
least $\kappa$ defective blocks is therefore at most $2^{1-2\nu\kappa}$.

\subsection{Controlling the sum of the means}
Write $Z=\sum_j\mu_j$. Its independent centred summands under the ideal
law are $Y_j(v)/B'$, bounded in absolute value by $\sqrt H A_\nu/B'\le1$.
Their total variance is at most $V_\nu M'/B'\le2S$. Thus by
\eqref{eq:selector-aux}, using $2\kappa\le S$,
\[
 \E_*\left(\frac{Z}{\delta_\nu\sqrt{SM'}}\right)^{2\kappa}
 \le \frac{2e^{2S}(2\kappa)!}{S^{2\kappa}2^{(\nu'-\nu/32)\kappa}}
 \le 2^{1+3S-27\nu\kappa/32}\le2^{-\nu\kappa/2}.
\]
Here $\nu\kappa\ge\max\{16S,\nu\}$. The norm of the expression inside
the parentheses is at most $M'2^{2\nu}/(\delta_\nu\sqrt{SM'})\le2^{3\nu}$.
By~\eqref{eq:selector-bias} its moment changes by at most
$2^{-700\nu\kappa+6\nu\kappa}$. Markov's inequality and the estimate
for defective blocks now bound the conditional probability of stage
failure by $2^{-\nu\kappa/4}$. This holds after any earlier history,
since the present seed is independent of the earlier arrays. Summing
over the stages gives a failure probability at most
\[
 \sum_{\nu>2048}2^{-2S-\nu/8}<2^{-s-5}.
\]

\subsection{The terminal test}
Again condition on the arrays. At the terminal scale let
\[
 Z=\sum_i y_i(v_i),\qquad V=0.26 M,\qquad A=A_\nu,\qquad
 u_*=(7/8)\sqrt{ML}.
\]
Under independent uniform terminal labels the summands are centred,
bounded in absolute value by $A$, with total variance at most $V$ by
\eqref{eq:selector-invariant}. In the partition argument
of~\eqref{eq:selector-moment}, a block of size $\ell\ge2$ contributes at
most $A^{\ell-2}$ times its summand's variance. For $j$ blocks the sum
over distinct indices is thus at most $A^{2s-2j}V^j$. This gives
\begin{align*}
 \E_* Z^{2s}
 &\le(2s-1)!!\,V^s\sum_{a=0}^{s-1}\frac{(2s^3A^2/V)^a}{(2a)!}\\
 &\le(2s-1)!!\,V^s\exp\left(\sqrt{2s^3A^2/V}\right).
\end{align*}
The final estimate uses $\cosh x\le e^x$ for $x\ge0$, with
$x=\sqrt{2s^3A^2/V}$. This gives an exponent at most
$\sqrt{2/0.26}\,s2^{-15\nu/32}\le0.001s$ since $M=S2^\nu$, $S\ge s$
and $\nu\ge1792$. Using the double factorial estimate in the proof of
Proposition~\ref{prop:explicit} and $0.52<(7/8)^2\log 2$ yields
\[
 \E_* (Z/u_*)^{2s}\le\sqrt2\, e^{-0.999s}
 \left(\frac{s}{s+2}\right)^s\le2^{-s-2}.
\]
Indeed $(1+2/s)^s\ge4$ by the first three binomial terms for $s\ge2$,
and $\sqrt2(2e^{-0.999})^2<1$. We have
$\mathcal A(Z/u_*)\le MBA/u_*\le2^{2\nu}$ since $S<2s$ and $B=2^\nu$.
The terminal bias changes the moment by at most
$2^{-10\nu s}2^{4\nu s}\le2^{-s-5}$. Hence the actual probability that
$|Z|>u_*$ is at most $2^{-s-2}+2^{-s-5}$.

If no stage failed and $|Z|\le u_*$, then~\eqref{eq:selector-step}
telescopes along the actual labels to give
\[
 |\Delta(U)|\le\sqrt{M_0}\left(\frac78\sqrt L+
 2\sqrt S\sum_{\nu>2048}\delta_\nu\right)<0.876\sqrt{M_0 L},
\]
using $S/L<3$. But $u\ge(15/17)\sqrt{M_0L}$ by~\eqref{eq:repair},
$q\ge17$ and $M_0<2t$. Thus $\Pr(|\Delta(U)|\ge u)\le(5/16)2^{-s}$.
Apply this to the ones and the zeros of the relabelled word and use
\eqref{eq:repair}. The error is at most $(5/8)2^{-s}$ for each fixed
translation, so averaging proves the required bound.

\subsection{Seed length and time}
Each array uses $2z\le4(\rho+\lceil\log_2 D\rceil)$ fair bits. Since
$\nu\kappa\le16S+\nu$ and $D\le S2^{2\nu}\nu$, this costs $O(s+\nu)$
bits per stage. While $\nu>2048$ we have $\nu'\le15\nu/16$, so there
are $O(\log(m+1))$ stages with $\sum\nu=O(m)$. The terminal labels
cost $O(s)$ bits as $\nu\le2048$. Including $m$ bits for translation
gives $O(m+s\log(m+1))$ bits in all. Each string has at most $n^2m$
bits, generated using successive field products with $z=O(s+m)$.
Storing the arrays and tracing all labels therefore takes polynomial
time in $n,s$. This work is external to the program: its transitions
still see only the level, state and input bit.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.

\def\bibliofont{\normalfont\normalsize}

\end{document}